\documentclass[11pt,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{hyperref}
\usepackage{enumitem}
\usepackage{microtype}

\hypersetup{
    colorlinks=true,
    linkcolor=blue,
    citecolor=blue,
    urlcolor=blue
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\begin{document}

\title[Axiomatic Foundations of Astrophysical Systems]{Axiomatic Foundations of Astrophysical Systems: Model-Independent Obstructions Between Equations of State, Observables, and Field Equations}

\author{Yuri Ximenes Lecca}
\thanks{Formerly publishing as Yuri Ximenes Martins.}
\address{Lemma Group, Brazil}
\email{ximenesyuri@gmx.ie}


\begin{abstract}
    Continuing the axiomatic program for astrophysics initiated in previous works, we introduce a gravity-model-independent and scale-independent definition of an \emph{astrophysical system} and of \emph{clusters of astrophysical systems} over arbitrary piecewise smooth spatial manifolds. A cluster is modeled as a subspace of piecewise differentiable sections of matter and gravitational bundles (modulo coincidence on dense open sets), endowed with macroscopic observable functionals and coupled through a parametric field operator $\mathcal{D}_{\mathrm{grav}}$ encompassing Newtonian gravity, General Relativity, and modified gravity theories ($f(R)$, Rastall, scalar-tensor, and MOND-type models). Restricting local equations of state to bounded extended-norm balls (which form affine Banach spaces on fixed partitions) and applying Implicit Function Theorems in locally convex spaces, we prove four universal obstruction theorems: (i) a direct multi-observable obstruction theorem; (ii) a gravity-coupled structural obstruction theorem via locally density-solvable field equations and reference evaluation operators; (iii) a causal lifting theorem for general acoustic cones; and (iv) an \emph{inverse obstruction theorem}, showing that combining causality-constrained equations of state with empirical observable relations induces \emph{a priori} bounds on the parameter space of the gravitational theory. We also prove that finite-dimensional gravity-coupled clusters are closed and nowhere dense in any Hausdorff locally convex topology, and apply our results to compact stars in Rastall and perturbative $f(R)$ gravity, Bowers--Liang anisotropic stars, and galaxies obeying the Baryonic Tully--Fisher Relation.
\end{abstract}

\maketitle

\section{Introduction}

The search for an axiomatic formulation of astrophysics dates back to the foundational treatises of Eddington \cite{Eddington} and Chandrasekhar \cite{Chandra}, who sought to deduce the macroscopic regularities of stars from general mathematical principles governing thermodynamic equilibrium and gravitation. In two previous works \cite{MartinsPRD,MartinsTOV}, this axiomatization problem was revisited from the perspective of infinite-dimensional functional analysis and differential topology. Specifically, in \cite{MartinsPRD} we introduced the notion of a \emph{cluster of stellar systems} of degree $(k,l)$ as a subspace of piecewise differentiable radial profiles $(p,\rho) \in C_{\mathrm{pw}}^k(I) \times C_{\mathrm{pw}}^l(I)$ endowed with extended norms in the sense of Beer and Vanderwerff \cite{Beer}, and proved that empirical mass-radius relations $g(M,R,\delta)=0$ combined with mass, radius, or causal bounds impose strict \emph{a priori} obstructions on the admissible equations of state $f(p,\rho,\epsilon)=0$. In \cite{MartinsTOV}, we specialized to clusters of Tolman--Oppenheimer--Volkoff (TOV) systems, formulating their classification problem in locally convex spaces and constructing a fifteen-dimensional space of extended analytic TOV solutions via pseudo-asymptotic limits and topological phase transitions of cavity and singularity submanifolds.

Despite their generality with respect to the equation of state and the mass-radius relation, the frameworks of \cite{MartinsPRD,MartinsTOV} retain three structural limitations when confronted with modern theoretical and observational astrophysics:
\begin{enumerate}[label=(\arabic*)]
    \item \textbf{Dependence on spherical symmetry and 1D intervals:} Defining a system solely as a pair of scalar functions $(p,\rho)$ on a one-dimensional radial interval $I \subset \mathbb{R}$ restricts the formalism to isotropic, spherically symmetric configurations. Realistic astrophysical objects often exhibit anisotropy (distinct radial and tangential pressures $p_r \neq p_t$ \cite{BowersLiang,Herrera}), rotation (axisymmetric domains), multi-component fluids, or non-trivial spatial topologies.
    \item \textbf{Restriction to the classical continuity equation:} In \cite{MartinsPRD}, the coupling between macroscopic observables $(M,R)$ and microscopic matter density $\rho$ was mediated solely by a scalar ordinary differential continuity equation $M'(R) = F(R,\rho)$, motivated by the classical spherical mass relation $M'(r) = 4\pi r^2 \rho(r)$. However, in modified theories of gravity---such as $f(R)$ gravity \cite{Sotiriou,Astashenok}, scalar-tensor and Horndeski theories \cite{Horndeski}, Rastall gravity \cite{Rastall,Oliveira}, or Eddington-inspired Born--Infeld (EiBI) gravity \cite{Banados}---as well as in full hydrostatic balance, the effective mass and pressure gradients depend on higher-order curvature derivatives, non-minimal matter-geometry couplings, pressure anisotropy, or auxiliary gravitational fields $\Phi$, modifying both the continuity equation and the hydrostatic operator.
    \item \textbf{Restriction to $(M,R)$ observables:} Contemporary multi-messenger astrophysics constrains compact objects and galaxies not merely through mass and radius, but through higher-multipole and dynamical observables: moment of inertia $I$, dimensionless tidal deformability $\Lambda_{\mathrm{tidal}}$, quadrupole moment $Q$ (the universal $I$--Love--$Q$ and compactness--Love relations \cite{YagiYunes,GW170817}), surface redshift $Z$, and, at galactic scales, asymptotic flat rotation velocities $V_{\mathrm{flat}}$ and disk/halo scale radii $R_d$ (such as the Baryonic Tully--Fisher Relation \cite{McGaugh}).
\end{enumerate}

The purpose of the present paper is to overcome all three limitations simultaneously. We formulate a definition of \emph{astrophysical system} and \emph{astrophysical cluster} that is completely independent of the underlying gravitational model, spatial dimension, and symmetry assumptions, and we prove universal structural and obstruction theorems based on it.

More precisely, in Section \ref{sec:definitions}, we define an astrophysical system of degree $(k,l,m)$ over a piecewise smooth spatial manifold $\Sigma$ as a triple $\mathcal{S} = (p,\rho,\Phi)$ of piecewise differentiable sections of matter and gravitational bundles, belonging to an extended normed space $C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ topologized by canonical extended norms (whose bounded component $C_{\mathrm{pw},b}^{k,l,m}(\Sigma)$ and fixed-partition strata carry canonical locally convex and affine Banach structures). A cluster of astrophysical systems $\mathcal{A} \subset C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ is equipped with:
\begin{itemize}
    \item a finite tuple of macroscopic \emph{observable functionals} $\mathcal{O} = (\mathcal{O}_1,\dots,\mathcal{O}_N) : \mathcal{A} \to \mathbb{R}^N$;
    \item a parametric \emph{gravity-matter coupling operator} $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha) = 0$, where $\alpha \in A_{\mathrm{grav}}$ ranges over an ordered Banach or locally convex space of gravitational theory parameters (encoding, e.g., Newton's constant $G$, post-Newtonian parameters, Rastall or $f(R)$ curvature couplings, or MOND acceleration scales), together with a reference evaluation/trace operator $\mathrm{ev}_\Gamma$ extracting the characteristic density $\rho_\Gamma := \mathrm{ev}_\Gamma(\rho)$;
    \item \emph{state functions} $f(p,\rho,\epsilon) = 0$ and \emph{observable relations} $g(\mathcal{O},\delta) = 0$.
\end{itemize}

In Section \ref{sec:theorems}, by noting that open extended-norm balls around a reference configuration carry a canonical affine Banach structure and applying the Implicit Function Theorem for locally convex spaces \cite{Hiltunen,Glockner} together with partial orderings induced by positive cones, we establish four main obstruction results:
\begin{itemize}
    \item \textbf{Theorem \ref{thm:direct_obs} (Direct Multi-Observable Obstruction):} Bounds on the macroscopic observables $\mathcal{O} = (\mathcal{O}_1,\dots,\mathcal{O}_N)$ in a cluster endowed with a locally monotone observable relation $g(\mathcal{O},\epsilon)=0$ induce \emph{a priori} bounds on every monotonically locally integrable (MLI) state function $f(p,\rho,\epsilon)$ and, when $f$ is fully MLI, on the generalized acoustic propagation speeds $v^2 = \partial_\rho \xi$.
    \item \textbf{Theorem \ref{thm:grav_coupled} (Gravity-Coupled Structural Obstruction):} When the state function and observable relation depend on independent parameters $\epsilon$ and $\delta$, any \emph{locally density-solvable} gravity-matter coupling operator $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha)=0$ bridges the two: bounds on the observables $\mathcal{O}$, their boundary jets, and the gravitational parameters $\alpha$ induce bounds on the reference matter density $\rho_\Gamma = \mathrm{ev}_\Gamma(\rho)$ and hence on any MLI state function and its speed of sound.
    \item \textbf{Theorem \ref{thm:causal_lifting} (Causal Lifting in General Gravity):} Conversely, imposing an invertible causal cone condition $v^2(\rho_\Gamma,\epsilon) \preceq v_0^2(\rho_\Gamma)$ on the generalized acoustic operator lifts, via the gravity-matter coupling $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha)=0$, to upper bounds on the admissible state functions in terms of the observable parameters $\delta$ and gravitational parameters $\alpha$.
    \item \textbf{Theorem \ref{thm:inverse_grav} (Inverse Obstruction Theorem for Gravity Models):} By exploiting the symmetry between matter parameters $\epsilon$, observable parameters $\delta$, and gravitational parameters $\alpha$ in our axiomatic setup, we prove that if the equation of state is constrained within a known physical regime (e.g., from nuclear physics or relativistic causality) and the cluster obeys an empirical observable relation $g(\mathcal{O},\delta)=0$, then any locally $\alpha$-invertible gravity coupling $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha)=0$ suffers \emph{a priori} upper or lower bounds on the gravitational parameter space $A_{\mathrm{grav}}$ (depending on the co- or contra-monotonicity of the gravity solver). This turns empirical astrophysical scaling relations into rigorous mathematical falsifiability tests for modified gravity models.
\end{itemize}

In Section \ref{sec:rigidity}, we study the global linear and topological structure of gravity-coupled clusters $\mathcal{A}_\Sigma^{k,l,m}(\alpha) = \mathrm{span}(\mathcal{D}_{\mathrm{grav}}(\cdot,\alpha)^{-1}(0)) \subset C_{\mathrm{pw}}^{k,l,m}(\Sigma)$, generalizing the topological rigidity argument of \cite{MartinsTOV} to arbitrary gravity models (Theorem \ref{thm:rigidity}) and comparing the linear span with the nonlinear equilibrium manifold $\mathcal{M}_{\mathrm{sol}}(\alpha)$. In Section \ref{sec:applications}, we illustrate the power and versatility of the general formalism with concrete applications across different gravity regimes and spatial scales: (1) compact stars in Rastall and perturbative $f(R) = R + \alpha R^2$ gravity, deriving explicit analytic and numerical bounds on the gravity parameter $\alpha$ from $(M,R)$ and 3-observable $(M,R,\Lambda_{\mathrm{tidal}})$ tidal deformability relations; (2) anisotropic relativistic fluid spheres coupled via the Bowers--Liang hydrostatic equation with distinct radial and tangential sound speeds; and (3) galactic-scale astrophysical systems obeying the Baryonic Tully--Fisher Relation coupled to halo dispersion bounds. We conclude in Section \ref{sec:conclusion} by outlining the sequel papers in this series.

\section{General Astrophysical Systems and Clusters}\label{sec:definitions}

\subsection{Piecewise Differentiable Section Spaces and Extended Norms}

To liberate the formalism of \cite{MartinsPRD,MartinsTOV} from one-dimensional intervals while preserving its analytical advantages, let $\Sigma$ be a $d$-dimensional smooth manifold (possibly with corners or piecewise smooth boundary $\partial\Sigma$), which represents the spatial domain (or symmetry quotient) of an astrophysical configuration. For instance, $\Sigma = I \subset [0,\infty)$ for spherically symmetric radial profiles, $\Sigma = I \times [0,\pi]$ for axisymmetric rotating or tidally deformed configurations, or $\Sigma \subset \mathbb{R}^3$ for general three-dimensional configurations.

Let $\pi : E \to \Sigma$ be a finite-dimensional normed vector bundle over $\Sigma$ equipped with a Riemannian metric on $\Sigma$ and a compatible bundle connection $\nabla$, so that higher-order covariant derivatives $\nabla^j u$ of smooth sections $u \in \Gamma^\infty(\Sigma; E)$ and their pointwise norms $|\nabla^j u(x)|_E$ are canonically defined.

\begin{definition}[Piecewise $C^k$ Sections and Extended Norm Topology]\label{def:piecewise_space}
A section $u : \Sigma \to E$ is said to be \emph{piecewise $C^k$-differentiable} if there exists a finite family of pairwise disjoint open subsets $\{\Sigma_a\}_{a=1}^{m_{\mathcal{P}}}$ of $\Sigma$ such that $\overline{\bigcup_{a=1}^{m_{\mathcal{P}}} \Sigma_a} = \Sigma$ and the restriction $u|_{\Sigma_a}$ belongs to $C^k(\Sigma_a; E)$ for each $a=1,\dots,m_{\mathcal{P}}$.

To ensure that the resulting function space is Hausdorff, two such sections $u_1, u_2$ are identified ($u_1 \sim u_2$) whenever they coincide on a dense open subset of $\Sigma$ on which both are $C^k$. For each equivalence class $u$, its intrinsic \emph{singular/discontinuity locus} $\mathrm{Sing}(u) \subset \Sigma$ is defined as the complement of the largest open subset of $\Sigma$ on which $u$ admits a $C^k$ representative (so that $\mathrm{Sing}(u) \subset \Sigma \setminus \bigcup_{a=1}^{m_{\mathcal{P}}} \Sigma_a$ is closed and nowhere dense). The quotient vector space of equivalence classes, denoted by $C_{\mathrm{pw}}^k(\Sigma; E)$, is endowed with the canonical \emph{extended norm} (or generalized norm in the sense of Beer and Vanderwerff \cite{Beer})
\begin{equation}\label{eq:extended_norm}
    \|u\|_k := \max_{0 \le j \le k} \sup_{x \in \Sigma \setminus \mathrm{Sing}(u)} |\nabla^j u(x)|_E \in [0,\infty].
\end{equation}
\end{definition}

Because the union of two nowhere dense closed sets is again nowhere dense, the supremum in \eqref{eq:extended_norm} is independent of the choice of representative, and $\|u\|_k = 0$ if and only if $u(x) = 0$ on $\Sigma \setminus \mathrm{Sing}(u)$, i.e., $u = 0$ in $C_{\mathrm{pw}}^k(\Sigma; E)$. Thus $\|\cdot\|_k$ satisfies all axioms of a norm on $C_{\mathrm{pw}}^k(\Sigma; E)$ except that it may take the value $+\infty$. As established in \cite{Beer}, $\|\cdot\|_k$ turns $C_{\mathrm{pw}}^k(\Sigma; E)$ into an \emph{extended normed linear space} whose canonical topology $\tau_k$, generated by the open balls $B_r(u_0) = \{u \in C_{\mathrm{pw}}^k(\Sigma; E) : \|u - u_0\|_k < r\}$ for $r > 0$, makes $\big(C_{\mathrm{pw}}^k(\Sigma; E), \tau_k\big)$ a Hausdorff topological abelian group with a base of convex open neighborhoods; its connected component of the origin is the clopen subspace of bounded sections $C_{\mathrm{pw},b}^k(\Sigma; E) := \{u \in C_{\mathrm{pw}}^k(\Sigma; E) : \|u\|_k < \infty\}$, on which $\tau_k$ restricts to a genuine normed (hence locally convex Hausdorff) topological vector space topology, while each coset $u_0 + C_{\mathrm{pw},b}^k(\Sigma; E)$ is a clopen affine normed manifold. When $\Sigma$ is compact (or when restricting to quasi-isometric metrics, fiber norms $|\cdot|_E$, and compatible connections $\nabla$ of uniformly bounded geometry with uniformly bounded difference tensor up to order $k-1$ on non-compact $\Sigma$), any two such choices yield equivalent extended norms and therefore induce the exact same topology $\tau_k$ and bounded subspace $C_{\mathrm{pw},b}^k(\Sigma; E)$. Notice that while the full space $C_{\mathrm{pw}}^k(\Sigma; E)$ is neither Banach nor Fr\'echet, for any fixed open partition $\mathcal{P} = \{\Sigma_a\}_{a=1}^{m_{\mathcal{P}}}$, the \emph{$\mathcal{P}$-regular stratum} $C_{\mathcal{P}}^k(\Sigma; E) := \big\{u \in C_{\mathrm{pw}}^k(\Sigma; E) : \mathrm{Sing}(u) \subset \Sigma \setminus \bigcup_{a=1}^{m_{\mathcal{P}}} \Sigma_a\big\} \cong C^k(\bigcup_{a=1}^{m_{\mathcal{P}}} \Sigma_a; E)$ is a subspace in which every open extended-norm ball $B_{r,\mathcal{P}}(u_0) := B_r(u_0) \cap C_{\mathcal{P}}^k(\Sigma; E)$ is isometric to an open ball in the affine Banach space $u_0 + C_b^k(\bigcup_{a=1}^{m_{\mathcal{P}}} \Sigma_a; E)$.

\subsection{Abstract Astrophysical Systems, Gravity Couplings, and Observables}

We now decompose the field content of an astrophysical configuration into thermodynamic/matter variables and gravitational/geometric potentials. Let $W_p$, $W_\rho$, and $W_{\mathrm{grav}}$ be finite-dimensional vector bundles over $\Sigma$, representing respectively:
\begin{itemize}
    \item \textbf{Stress/Pressure variables ($W_p$):} e.g., isotropic pressure $p$ ($W_p = \Sigma \times \mathbb{R}$), anisotropic pressures $(p_r, p_t)$ ($W_p = \Sigma \times \mathbb{R}^2$), or full spatial stress tensors paired with electromagnetic/entropic stresses;
    \item \textbf{Density variables ($W_\rho$):} e.g., total mass-energy density $\rho$, baryon number density $n_B$, or multi-species densities $(\rho_{\mathrm{baryon}}, \rho_{\mathrm{DM}})$;
    \item \textbf{Gravitational/Geometric variables ($W_{\mathrm{grav}}$):} e.g., enclosed mass function $M(r)$ and metric potentials $(\nu(r),\lambda(r))$ in General Relativity, tidal perturbation fields $H_2(r)$, the Newtonian potential $\Phi_N$, or additional scalar/tensor gravitational fields $(\phi, \mathcal{R}, \dots)$ in modified gravity theories.
\end{itemize}

\begin{definition}[Astrophysical System and Cluster]\label{def:astro_system}
Given non-negative integers $(k,l,m)$, an \emph{astrophysical system of degree $(k,l,m)$} over $\Sigma$ is a triple $\mathcal{S} = (p,\rho,\Phi)$ in the product extended normed space
\begin{equation}
    C_{\mathrm{pw}}^{k,l,m}(\Sigma) := C_{\mathrm{pw}}^k(\Sigma; W_p) \times C_{\mathrm{pw}}^l(\Sigma; W_\rho) \times C_{\mathrm{pw}}^m(\Sigma; W_{\mathrm{grav}}).
\end{equation}
A \emph{cluster of astrophysical systems} (or \emph{astrophysical cluster}) of degree $(k,l,m)$ is a vector subspace $\mathcal{A} \subset C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ endowed with the induced extended-norm topology $\tau_{k,l,m}$ (which restricts to a normed locally convex vector topology on its bounded subspace $\mathcal{A} \cap C_{\mathrm{pw},b}^{k,l,m}(\Sigma)$). When the gravitational potential $\Phi$ is left implicit or projected out, we denote by $\mathcal{A}_{\mathrm{mat}} \subset C_{\mathrm{pw}}^k(\Sigma; W_p) \times C_{\mathrm{pw}}^l(\Sigma; W_\rho)$ the underlying matter cluster.
\end{definition}

Macroscopic astrophysics characterizes each system $\mathcal{S} \in \mathcal{A}$ by a finite set of measurable quantities (mass, radius, moment of inertia, tidal deformability, luminosity, flat rotation velocity, etc.).

\begin{definition}[Macroscopic Observable Functionals and Bounded Subclusters]\label{def:observables}
An \emph{observable structure} on an astrophysical cluster $\mathcal{A}$ is an everywhere-defined, piecewise continuous map
\begin{equation}
    \mathcal{O} = (\mathcal{O}_1, \dots, \mathcal{O}_N) \in C_{\mathrm{pw}}^0(\mathcal{A}; \mathbb{R}^N),
\end{equation}
(i.e., a point-defined map $\mathcal{O} : \mathcal{A} \to \mathbb{R}^N$ that is continuous on a finite family of pairwise disjoint open subsets whose union is dense in $\mathcal{A}$, without passing to equivalence classes modulo nowhere dense subsets of $\mathcal{A}$ so that pointwise evaluation on nowhere dense equilibrium loci remains unambiguous), assigning to each system $\mathcal{S} = (p,\rho,\Phi) \in \mathcal{A}$ its tuple of macroscopic observables $\mathcal{O}(\mathcal{S}) \in \mathbb{R}^N$. Given a subset $K \subset \mathbb{R}^N$ defined by componentwise upper bounds $\mathcal{O}_i(\mathcal{S}) \le \mathcal{O}_{i,0}$ (resp.\ lower bounds $\mathcal{O}_i(\mathcal{S}) \ge \mathcal{O}_{i,0}$), we say that a subcluster $\mathcal{B} \subset \mathcal{A}$ is \emph{$\mathcal{O}$-bounded from above (resp.\ below) by $\mathcal{O}_0 = (\mathcal{O}_{1,0},\dots,\mathcal{O}_{N,0})$} if $\mathcal{O}(\mathcal{S}) \le \mathcal{O}_0$ (resp.\ $\mathcal{O}(\mathcal{S}) \ge \mathcal{O}_0$) in the componentwise order of $\mathbb{R}^N$ for all $\mathcal{S} \in \mathcal{B}$.
\end{definition}

\begin{example}[Recovering Classical Stellar Clusters]\label{ex:classical_stellar}
When $\Sigma = I \subset [0,\infty)$, $W_p = W_\rho = W_{\mathrm{grav}} = I \times \mathbb{R}$, $\Phi = M$ is the enclosed mass function, and $\mathcal{O} = (M,R) : \mathcal{A} \to \mathbb{R}^2$ assigns the total mass $M(\mathcal{S}) = M(R)$ and stellar radius $R(\mathcal{S})$, Definitions \ref{def:astro_system} and \ref{def:observables} recover precisely the clusters of stellar systems $\mathrm{Stellar}_I^{k,l,m}$ introduced in \cite{MartinsPRD,MartinsTOV} (when $k$ later denotes a polytropic stiffness constant in Section \ref{sec:applications}, we write $k_p$ for the pressure differentiability degree to avoid notation clash).
\end{example}

\begin{remark}[Representative-Independence and Continuity of Free-Boundary Observables]\label{rem:free_boundary_obs}
For free-boundary observables such as the stellar radius $R(\mathcal{S})$ in Example \ref{ex:classical_stellar}, because elements of $C_{\mathrm{pw}}^k(I;\mathbb{R})$ are equivalence classes modulo coincidence on dense open sets, $R(\mathcal{S})$ is defined in terms of the equivalence class $p \in C_{\mathrm{pw}}^k(I;\mathbb{R})$ via the interior continuous trace $\lim_{r \to R^-} p(r) = 0$ at the boundary of the connected regular interior $\Sigma_{\mathrm{int}} = (0, R(\mathcal{S}))$ where $p > 0$ (and set to $0$ on the trivial zero configuration). On any open stratum of $\mathcal{A}$ where the inward boundary pressure derivative is transversal ($\lim_{r \to R^-} p'(r) < 0$ with $k \ge 1$), the Implicit Function Theorem guarantees that $R(\mathcal{S})$---and hence the evaluated total mass $M(\mathcal{S}) = \lim_{r \to R(\mathcal{S})^-} M(r)$---is completely independent of the choice of representative and continuous with respect to the extended-norm topology $\tau_{k,l,m}$.
\end{remark}

Next, we formalize how a theory of gravity couples the matter variables $(p,\rho)$ to the gravitational potentials $\Phi$ and macroscopic observables $\mathcal{O}$. In any metric or non-metric theory of gravity, equilibrium configurations satisfy a system of field equations (e.g., modified Einstein equations $G_{\mu\nu} + \alpha H_{\mu\nu} = 8\pi G T_{\mu\nu}$ together with divergence laws $\nabla^\mu T_{\mu\nu} = Q_\nu$). To rigorously link equivalence classes of sections $\rho \in C_{\mathrm{pw}}^l(\Sigma; W_\rho)$ with finite-dimensional observable tuples $\mathcal{O}(\mathcal{S}) \in \mathbb{R}^N$, we restrict to clusters whose density sections admit a regular interior approach domain $\Sigma_{\mathrm{int}} \subset \Sigma \setminus \mathrm{Sing}(\rho)$ with reference locus $\Gamma \subset \overline{\Sigma}_{\mathrm{int}}$, and introduce a continuous \emph{reference evaluation (interior trace or averaging) operator}
\begin{equation}\label{eq:eval_operator}
    \mathrm{ev}_\Gamma : \mathcal{A}_\rho \subset C_{\mathrm{pw}}^l(\Sigma; W_\rho) \to W_{\rho,\Gamma}, \qquad \rho \mapsto \rho_\Gamma := \mathrm{ev}_\Gamma(\rho),
\end{equation}
taking values in an ordered Banach space $W_{\rho,\Gamma}$ (typically $W_{\rho,\Gamma} = \mathbb{R}^q$). Because $\Sigma_{\mathrm{int}} \setminus (\mathrm{Sing}(\rho_1) \cup \mathrm{Sing}(\rho_2))$ is dense in $\Sigma_{\mathrm{int}}$, the interior continuous trace $\mathrm{ev}_\Gamma(\rho) := \lim_{x \to \Gamma,\, x \in \Sigma_{\mathrm{int}}} \rho(x)$ (as well as any integral average over $\Sigma_{\mathrm{int}}$) is completely independent of the choice of representative in the quotient space $C_{\mathrm{pw}}^l(\Sigma; W_\rho)$, satisfies $|\mathrm{ev}_\Gamma(\rho)|_{W_{\rho,\Gamma}} \le \|\rho\|_0 \le \|\rho\|_l$, and is order-preserving whenever the fiber cone $W_{\rho,+}$ is closed. In concrete astrophysical problems, $\mathrm{ev}_\Gamma(\rho)$ represents either: (a) the interior boundary trace $\rho(R) := \lim_{r \to R^-} \rho(r)$ at a characteristic surface or fiducial radius $r=R$; (b) the central density $\rho_c = \rho(0^+) = \rho(R)/\rho_{\mathrm{rel}}$ linked to the surface via a relative density factor $\rho_{\mathrm{rel}} \in (0,1]$ \cite{MartinsPRD}; or (c) the volume-averaged density $\bar{\rho} = \mathrm{Vol}(\Sigma_{\mathrm{int}})^{-1}\int_{\Sigma_{\mathrm{int}}} \rho\, dV$.

\begin{definition}[Gravity-Matter Coupling Operator and Local Density-Solvability]\label{def:gravity_coupling}
Let $A_{\mathrm{grav}}$ be an ordered topological vector space of \emph{gravitational theory parameters} (e.g., couplings $\alpha \in A_{\mathrm{grav}}$ parametrizing deviations from Newtonian or Einsteinian gravity). A \emph{gravity-matter coupling operator} on a cluster $(\mathcal{A},\mathcal{O})$ is a map
\begin{equation}
    \mathcal{D}_{\mathrm{grav}} : \mathcal{A} \times A_{\mathrm{grav}} \to \mathcal{V},
\end{equation}
where $\mathcal{V}$ is a locally convex space, such that a system $\mathcal{S} = (p,\rho,\Phi) \in \mathcal{A}$ is in gravitational equilibrium for the theory parameter $\alpha \in A_{\mathrm{grav}}$ if and only if
\begin{equation}\label{eq:grav_eq}
    \mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha) = 0.
\end{equation}
Suppose that along an observable relation, one subset of dependent observables $\mathcal{O}_{\mathrm{dep}}$ (such as total mass $M$ or rotation velocity $V$) is expressed as a piecewise $C^s$-differentiable function $\mathcal{O}_{\mathrm{dep}} = \mu(\mathcal{O}_{\mathrm{ind}},\delta)$ of the remaining independent observables $\mathcal{O}_{\mathrm{ind}}$ (such as radius $R$ or tidal deformability $\Lambda_{\mathrm{tidal}}$) and observable parameters $\delta \in F$, so that the $s$-jet $J^s \mathcal{O}(\delta) := (\mathcal{O}_{\mathrm{ind}}, \mathcal{O}_{\mathrm{dep}}, \partial \mathcal{O}_{\mathrm{dep}}, \dots, \partial^s \mathcal{O}_{\mathrm{dep}})$ is well-defined, and that the cluster is \emph{$s$-th order boundary jet-compatible} at $\Gamma$. Specifically, writing $\mathcal{O}_{\mathrm{ind}} = (\mathcal{O}_{\mathrm{geom}}, \mathcal{O}_{\mathrm{aux}})$ for the geometric coordinate $\mathcal{O}_{\mathrm{geom}}$ parametrizing the reference boundary locus $\Gamma$ together with any auxiliary macroscopic observables $\mathcal{O}_{\mathrm{aux}}$, $s$-th order boundary jet-compatibility means that the internal boundary derivatives $\partial_r^j \Phi|_\Gamma$ ($1 \le j \le s$) are determined by the macroscopic geometric jet derivatives $\partial_{\mathcal{O}_{\mathrm{geom}}}^j \mu(\mathcal{O}_{\mathrm{geom}},\mathcal{O}_{\mathrm{aux}};\delta)$ via fixed non-zero jet homology factors $\kappa_{\mathrm{hom},j}$ as $\partial_r^j \Phi|_\Gamma = \kappa_{\mathrm{hom},j}^{-1}\partial_{\mathcal{O}_{\mathrm{geom}}}^j \mu$. For instance, when $\mathcal{O}_{\mathrm{geom}} = R$, $\mathcal{O}_{\mathrm{aux}} = \Lambda_{\mathrm{tidal}}$, and $\mathcal{O}_{\mathrm{dep}}(R) = m(R;R)$ where $m(r;R)$ is the internal enclosed mass profile of the star of radius $R$ (whose first total derivative obeys the Leibniz rule $\partial_R M(R) = \partial_r m(r;R)|_{r=R} + \partial_R m(r;R)|_{r=R}$), this reduces for $j=1$ with $\kappa_{\mathrm{hom}} := |\kappa_{\mathrm{hom},1}| > 0$ to $\partial_r m(R;R) = \kappa_{\mathrm{hom}}^{-1}|\partial_R \mu|$, and for $1 \le j \le s$ to a single positive constant $\kappa_{\mathrm{hom},j} = \kappa_{\mathrm{hom}} > 0$ on positive-slope homologous/envelope families where $m(r;R) = \kappa_{\mathrm{hom}}^{-1}M(r)$ has $\partial_R m(r;R) \equiv 0$ (with $\kappa_{\mathrm{hom}} = 1$ for strictly nested profiles). Given a reference evaluation operator $\mathrm{ev}_\Gamma$ as in \eqref{eq:eval_operator} and a continuous reference projection/trace operator $\mathrm{ev}_\Gamma^{\mathcal{V}} : \mathcal{V} \to \mathcal{V}_\Gamma$ into a Banach space $\mathcal{V}_\Gamma$, we say that $\mathcal{D}_{\mathrm{grav}}$ induces a \emph{locally density-solvable structural equation of order $s$} if, along $s$-th order boundary jet-compatible clusters, the evaluated equilibrium equation $\mathrm{ev}_\Gamma^{\mathcal{V}}\big(\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha)\big) = 0$ factors through a reduced structural relation
\begin{equation}\label{eq:structural_reduction}
    \mathcal{K}\big(J^s\mathcal{O}(\delta), \rho_\Gamma, \alpha\big) = 0
\end{equation}
that can be locally solved for the reference density $\rho_\Gamma = \mathrm{ev}_\Gamma(\rho) \in W_{\rho,\Gamma}$ in terms of $(J^s\mathcal{O}(\delta), \alpha)$: that is, there exists a local map $\Psi_{\mathrm{grav}}$ such that
\begin{equation}\label{eq:rho_solved}
    \rho_\Gamma = \Psi_{\mathrm{grav}}\big(J^s\mathcal{O}(\delta), \alpha\big).
\end{equation}
If $\Psi_{\mathrm{grav}}$ is monotone with respect to the components of $J^s\mathcal{O}(\delta)$ and $\alpha$ (with respect to fixed ordering cones), we say that $\mathcal{D}_{\mathrm{grav}}$ is \emph{monotonically density-solvable}. More generally, on non-homologous equilibrium sequences where the ratio between the internal boundary jet $\partial_r^j \Phi|_\Gamma$ and the macroscopic observable jet $\partial_{\mathcal{O}_{\mathrm{geom}}}^j \mu$ varies across the cluster away from critical turning points (including variations induced by $\mathcal{O}_{\mathrm{aux}}(R)$ along a 1-parameter sequence), all obstruction inequalities in Section \ref{sec:theorems} remain valid by replacing $\kappa_{\mathrm{hom},j}$ with its uniform upper or lower envelope bound $\kappa_{\mathrm{hom},j} \in [\kappa_{\min,j}, \kappa_{\max,j}] \subset (0,\infty)$ over the subcluster.
\end{definition}

\begin{remark}[Physical Realizations and Envelope Bounds for Boundary Jet-Compatibility]\label{rem:jet_compatibility_physics}
In astrophysical applications, $s$-th order boundary jet-compatibility arises in two distinct ways:
\begin{enumerate}[label=(\alph*)]
    \item \emph{Homologous, Strictly Nested, or Crust-Transition Families:} When a cluster describes stars sharing a common universal envelope or crust profile $m(r;R) = \kappa_{\mathrm{hom}}^{-1}M(r)$ evaluated at a fiducial transition locus $\Gamma$ ($r = R_\Gamma$), the partial derivative with respect to the sequence parameter vanishes ($\partial_R m(r;R) \equiv 0$), so that $\partial_r^j m(R_\Gamma;R_\Gamma) = \kappa_{\mathrm{hom}}^{-1} M^{(j)}(R_\Gamma)$ holds with a constant factor $\kappa_{\mathrm{hom},j} = \kappa_{\mathrm{hom}} > 0$ for all $1 \le j \le s$ (with $\kappa_{\mathrm{hom}} = 1$ for strictly nested profiles).
    \item \emph{General Non-Homologous Equilibrium Sequences:} Along a single-EoS relativistic sequence parametrized by central density $\rho_c$ (or radius $R$) on any compact radius interval $[R_1, R_2]$ disjoint from critical turning or inflection points where $\partial_r^j m(r;R)|_{r=R} = 0$ or $\frac{d^j M(R)}{dR^j} = 0$, the smooth jet ratio functions
    \begin{equation}
        \kappa_{\mathrm{hom},j}(R) := \left(\left.\frac{\partial^j m(r;R)}{\partial r^j}\right|_{r=R}\right)^{-1} \frac{d^j M(R)}{dR^j} \qquad (1 \le j \le s)
    \end{equation}
    are continuous and non-vanishing on $[R_1, R_2]$, and hence attain finite, strictly positive extremal envelope bounds $0 < \kappa_{\min,j} \le |\kappa_{\mathrm{hom},j}(R)| \le \kappa_{\max,j} < \infty$. Substituting $\kappa_{\min,j}$ or $\kappa_{\max,j}$ according to the monotonicity of $\Psi_{\mathrm{grav}}$ and $\Theta_{\mathrm{grav}}$ yields rigorous, parameter-free bounds across non-homologous sequences.
\end{enumerate}
\end{remark}

\begin{remark}[Independence of the Gravity Model]\label{rem:model_independence}
Definition \ref{def:gravity_coupling} is completely independent of the specific gravitational action.
\begin{enumerate}[label=(\roman*)]
    \item In Newtonian gravity and standard General Relativity for spherical stars, $\mathcal{O} = (M,R)$, $\rho_\Gamma = \rho(R)/\rho_{\mathrm{rel}}$, and the continuity component of $\mathcal{D}_{\mathrm{grav}}$ is $m'(R) - 4\pi R^2 \rho(R) = 0$, which is of order $s=1$ with $\Psi_{\mathrm{grav}}(R,M,M') = |M'|/(4\pi \kappa_{\mathrm{hom}}\rho_{\mathrm{rel}} R^2)$.
    \item In Rastall gravity \cite{Rastall,Oliveira}, where $\nabla^\mu T_{\mu\nu} = \lambda \nabla_\nu \mathcal{R}$ ($\mathcal{R}$ being the Ricci scalar) and $\alpha = \kappa\lambda$ is the dimensionless Rastall parameter, the effective energy density is $\rho_{\mathrm{eff}} = \frac{(1-3\alpha)\rho - 3\alpha p}{1-4\alpha}$, modifying both the mass continuity equation and hydrostatic balance and yielding an $\alpha$-dependent solver $\rho_\Gamma = \Psi_{\mathrm{grav}}(R,M,M',\alpha)$ (see Section \ref{subsec:modified_tov}).
    \item In perturbative $f(R) = R + \alpha R^2$ (Starobinsky) gravity \cite{Arapoglu,Astashenok}, the modified continuity equation includes $\mathcal{O}(\alpha)$ higher-derivative terms involving $M''(R)$ and $M'''(R)$, giving a locally density-solvable structural equation of order $s=3$.
\end{enumerate}
\end{remark}

\subsection{State Functions, Observable Relations, and Causal Cones in Locally Convex Spaces}

To handle multi-parameter equations of state, multi-observable empirical relations, and modified gravity couplings within a unified differential calculus on locally convex spaces, we work with ordered Banach spaces. Recall that a topological vector space $X$ equipped with a closed convex cone $X_+ \subset X$ (satisfying $X_+ + X_+ \subset X_+$, $\mathbb{R}_{\ge 0} X_+ \subset X_+$, and $X_+ \cap (-X_+) = \{0\}$) carries a canonical partial order: $x_1 \preceq_X x_2$ if and only if $x_2 - x_1 \in X_+$. A map $\phi : U \subset X \to Y$ between ordered topological vector spaces is \emph{co-monotone} (or \emph{monotone non-decreasing}) if $x_1 \preceq_X x_2$ implies $\phi(x_1) \preceq_Y \phi(x_2)$, and \emph{contra-monotone} (or \emph{antitone / monotone non-increasing}) if $x_1 \preceq_X x_2$ implies $\phi(x_2) \preceq_Y \phi(x_1)$ (which is equivalent to being co-monotone with respect to the opposite cone $-Y_+$). When no ambiguity arises, ``monotone'' without qualification refers to co-monotonicity; when an argument is contra-monotone, upper bounds on the input invert to lower bounds on the output.

On the section spaces $C_{\mathrm{pw}}^k(\Sigma; W_p)$ and $C_{\mathrm{pw}}^l(\Sigma; W_\rho)$, fixing closed convex cones $W_{p,+} \subset W_p$ and $W_{\rho,+} \subset W_\rho$ in the fibers induces canonical pointwise positive cones: $\rho_1 \preceq \rho_2$ if and only if $\rho_2(x) - \rho_1(x) \in W_{\rho,+}|_x$ on a dense open subset of $\Sigma$, which by the closedness of $W_{\rho,+}$ immediately implies $\rho_{1,\Gamma} \preceq \rho_{2,\Gamma}$ under the interior limit or integral averaging map $\mathrm{ev}_\Gamma$.

Let us also make precise how Implicit Function Theorems apply to state functions on $\mathcal{A}_{\mathrm{mat}} \times E$ (or $\mathcal{A} \times E$ for quasi-local equations of state that depend parametrically on $\Phi$). As noted in \cite{MartinsPRD}, the classical Banach IFT \cite{Cartan} and the Nash--Moser theorem for Fr\'echet spaces cannot be applied globally to $C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ because the latter is neither Banach nor Fr\'echet (and even its bounded connected component $C_{\mathrm{pw},b}^{k,l,m}(\Sigma)$ is an \emph{incomplete} normed space, since uniform limits of piecewise differentiable sections with unfixed finite partitions may accumulate infinitely many jump discontinuities). However, Hiltunen \cite{Hiltunen} and Gl\"ockner \cite{Glockner} established Implicit Function Theorems for maps $F : P \times Z \to Y$ where $P$ is an arbitrary locally convex (or topological) vector space---which need not be complete---and only the solved variable space $Z$ and target space $Y$ must be complete Banach spaces. In our setting:
\begin{enumerate}[label=(\alph*)]
    \item On the $\mathcal{P}$-regular stratum $C_{\mathcal{P}}^k(\Sigma; W_p)$ associated with any fixed open partition $\mathcal{P} = \{\Sigma_a\}_{a=1}^{m_{\mathcal{P}}}$, the open extended-norm ball $B_{r,\mathcal{P}}(p_0) = \{p \in C_{\mathcal{P}}^k(\Sigma; W_p) : \|p - p_0\|_k < r\}$ around $p_0 \in C_{\mathcal{P}}^k(\Sigma; W_p)$ is isometric to an open ball in the complete affine Banach space $p_0 + C_b^k(\bigcup_{a=1}^{m_{\mathcal{P}}} \Sigma_a; W_p)$;
    \item Whereas the classical Banach IFT \cite{Cartan} suffices when both $p$ and $\rho$ are restricted to a fixed partition $\mathcal{P}$ and a Banach parameter space $E$, the Hiltunen--Gl\"ockner IFT \cite{Hiltunen,Glockner} applies more generally whenever the solved variable $p$ and target $Y_f$ lie in complete Banach spaces while the parameter variables $(\rho,\Phi,\epsilon)$ vary in an arbitrary locally convex or incomplete normed space $P$. Specifically, for reference-locus relations evaluated via $\mathrm{ev}_\Gamma$ into the complete finite-dimensional Banach fiber $Y_f = W_{p,\Gamma}$ (for arbitrary degrees $(k,l,m)$), $(\rho,\Phi)$ may vary freely over an open extended-norm ball $B_{r_\rho}(\rho_0) \times B_{r_\Phi}(\Phi_0)$ of the incomplete normed space $C_{\mathrm{pw},b}^l(\Sigma; W_\rho) \times C_{\mathrm{pw},b}^m(\Sigma; W_{\mathrm{grav}})$ with unfixed partition; similarly, for Nemytskii (superposition) operators $f(p,\rho,\epsilon)(x) = f_0(p(x),\rho(x),\epsilon)$ induced by a $C^{k+2}$ fiber map $f_0 : W_p \times W_\rho \times E \to W_p$ (with $f_0$ and its fiber derivatives up to order $k+2$ uniformly bounded on bounded fiber subsets of $W_p \times W_\rho$ so as to ensure continuous Fr\'echet differentiability on $C_b^k$, preserving the singular locus $\Sigma \setminus \bigcup_{a=1}^{m_{\mathcal{P}}} \Sigma_a$) when $l \ge k$, evaluated around a bounded reference configuration $(p_0,\rho_0)$ on $B_{r_p,\mathcal{P}}(p_0) \times B_{r_\rho,\mathcal{P}}(\rho_0) \times W$ (and possibly depending parametrically on auxiliary fields $\Phi$ or parameters in an incomplete normed or locally convex space $P$), $f$ maps $(p - p_0, \rho - \rho_0, \epsilon)$ from an open subset of a product of locally convex and Banach spaces into the complete Banach space $Y_f = C_b^k(\bigcup_{a=1}^{m_{\mathcal{P}}} \Sigma_a; W_p)$.
\end{enumerate}
Consequently, whenever the partial Fr\'echet derivative $\partial_p f$ is an invertible continuous linear operator on the bounded Banach component around $p_0$, the Hiltunen--Gl\"ockner IFT rigorously guarantees unique local solvability $p = \xi(\rho,\epsilon)$ and differentiability with respect to $\rho$ and $\epsilon$. Throughout Section \ref{sec:theorems}, whenever local implicit solvers ($\xi, \eta, \Psi_{\mathrm{grav}}, \Upsilon, \Theta_{\mathrm{grav}}$) are evaluated along an $\mathcal{O}$-bounded subcluster up to extremal bound tuples $(\mathcal{O}_0, \{M_\beta(\delta)\}, \rho_{\mathrm{caus}}(\epsilon_0), \alpha_0)$, we implicitly restrict to subclusters contained within a single order-convex (box-adapted) Hiltunen--Gl\"ockner solvability chart containing the order interval between the subcluster evaluations and the extremal bound tuple.

\begin{definition}[State Functions and Generalized Speed of Sound]\label{def:state_function}
Let $\mathcal{A}$ be an astrophysical cluster and let $(E, E_+)$ be an ordered Banach space of thermodynamic/microphysical parameters. A \emph{state function} on $\mathcal{A}$ is a map
\begin{equation}
    f : \mathcal{A}_{\mathrm{mat}} \times E \to Y_f
\end{equation}
(or $f : \mathcal{A} \times E \to Y_f$ for \emph{quasi-local state functions} depending parametrically on gravitational potentials $\Phi$ or macroscopic observables $\mathcal{O}$, in which case partial derivatives with respect to $p$ and $\rho$ are taken at fixed $\Phi$), where $(Y_f, Y_{f,+})$ is an ordered Banach space (such as $W_{p,\Gamma} = \mathbb{R}^r$ under $\mathrm{ev}_\Gamma$ or $C_b^k(\bigcup_{a=1}^{m_{\mathcal{P}}} \Sigma_a; W_p)$).
\begin{enumerate}[label=(\arabic*)]
    \item We say that $f$ is \emph{locally integrable at $p_0 \in C_{\mathcal{P}}^k(\Sigma; W_p)$} if the equation of state $f(p,\rho,\epsilon) = 0$ can be locally solved for $p$: there exist open neighborhoods $U \subset B_{r,\mathcal{P}}(p_0) \subset C_{\mathcal{P}}^k(\Sigma; W_p)$ of $p_0$, $V \subset C_{\mathcal{P}}^l(\Sigma; W_\rho)$ (or $U \subset W_{p,\Gamma}$ and $V \subset C_{\mathrm{pw},b}^l(\Sigma; W_\rho)$ factoring through $V_\Gamma \subset W_{\rho,\Gamma}$ under $\mathrm{ev}_\Gamma$), and $W \subset E$, together with a map $\xi : V \times W \to U$, such that
    \begin{equation}
        f\big(\xi(\rho,\epsilon),\rho,\epsilon\big) = 0 \quad \text{for all } (\rho,\epsilon) \in V \times W.
    \end{equation}
    \item If the implicit pressure map $\xi(\rho,\epsilon)$ is monotone in both variables $(\rho,\epsilon)$ with respect to the positive pressure cone $W_{p,+}$ and $f(p,\rho,\epsilon)$ is monotone in $(\rho,\epsilon)$ with respect to $Y_{f,+}$, we say that $f$ is a \emph{monotonically locally integrable (MLI)} state function. Note that by implicit differentiation ($\partial_\epsilon \xi = -(\partial_p f)^{-1}\partial_\epsilon f$ and $\partial_\rho \xi = -(\partial_p f)^{-1}\partial_\rho f$), whenever $f$ is $C^1$ and $(\partial_p f)^{-1} : Y_{f,+} \to -W_{p,+}$ is cone-inverting---as in canonical state functions $f(p,\rho,\epsilon) = p - \xi(\rho,\epsilon)$ with $\partial_p f = \mathrm{id} > 0$ and $Y_{f,+} := -W_{p,+}$---monotonicity of $\xi(\rho,\epsilon)$ in $(\rho,\epsilon)$ follows automatically from that of $f(p,\rho,\epsilon)$, with $f(p,\rho,\epsilon_1) \preceq_{Y_f} f(p,\rho,\epsilon_2) \Longleftrightarrow f(p,\rho,\epsilon_1) \succeq_{W_p} f(p,\rho,\epsilon_2) \Longleftrightarrow \xi(\rho,\epsilon_1) \preceq_{W_p} \xi(\rho,\epsilon_2)$. Throughout what follows, an upper (resp.\ lower) bound on an MLI state function $f$ refers equivalently to the physical pressure upper (resp.\ lower) bound $p = \xi(\rho,\epsilon) \preceq_{W_p} \xi(\rho,\epsilon_0)$ in $W_{p,+}$ and to $f(p,\rho,\epsilon) \preceq_{Y_f} f(p,\rho,\epsilon_0)$ in $Y_{f,+}$.
    \item When $\xi$ is differentiable with respect to $\rho$, we define the \emph{generalized squared speed of sound} (or \emph{acoustic operator}) near $p_0$ as the partial derivative
    \begin{equation}\label{eq:sound_speed}
        v^2(\rho,\epsilon) := \partial_\rho \xi(\rho,\epsilon),
    \end{equation}
    ordered by the positive operator cone mapping the positive density cone into the positive pressure cone (which for a pointwise Nemytskii equation of state $\xi(\rho,\epsilon)(x) = \xi_0(\rho(x),\epsilon)$ corresponds to the pointwise fiber bundle cone $\mathrm{Hom}_+(W_\rho, W_p)$ on a dense open subset of $\Sigma$, and when evaluated at the reference locus $\Gamma$ gives a finite-dimensional matrix/vector of squared acoustic phase speeds $v^2(\rho_\Gamma,\epsilon) \in \mathrm{Hom}(W_{\rho,\Gamma}, W_{p,\Gamma})$ ordered by $\mathrm{Hom}_+(W_{\rho,\Gamma}, W_{p,\Gamma})$). If $f$ is MLI and $v^2(\rho,\epsilon)$ is also monotone in $(\rho,\epsilon)$, we say that $f$ is \emph{fully monotonically locally integrable (fully MLI)} at $p_0$.
\end{enumerate}
\end{definition}

\begin{definition}[Causal Cone Condition]\label{def:causal}
Let $f$ be a fully MLI state function at $p_0$ on an astrophysical cluster $\mathcal{A}$. A \emph{causal condition} for $f$ near $p_0$ is an order upper bound
\begin{equation}\label{eq:causal_bound}
    v^2(\rho_\Gamma,\epsilon) \preceq v_0^2(\rho_\Gamma),
\end{equation}
where $v_0^2(\rho_\Gamma)$ is a reference threshold function (e.g., the squared speed of light $c^2 = 1$ in relativistic theories, or the maximum stable Alfv\'en/acoustic phase speed in magneto-hydrodynamic or anisotropic media). We say that the causal condition is \emph{locally monotone invertible for $\epsilon$} if the map $\epsilon \mapsto v^2(\rho_\Gamma,\epsilon)$ can be locally inverted to write $\epsilon = \Upsilon(v^2,\rho_\Gamma)$ monotonically in $v^2$, and the composite threshold map $\rho_\Gamma \mapsto \Upsilon\big(v_0^2(\rho_\Gamma),\rho_\Gamma\big)$ is monotone (either co-monotone or contra-monotone, with respect to fixed cones). Similarly, we say that \eqref{eq:causal_bound} is \emph{locally monotone invertible for $\rho_\Gamma$} if \eqref{eq:causal_bound} is equivalent to an upper bound $\rho_\Gamma \preceq \rho_{\mathrm{caus}}(\epsilon)$ for a monotone map $\epsilon \mapsto \rho_{\mathrm{caus}}(\epsilon)$.
\end{definition}

\begin{definition}[Observable Relation Function]\label{def:observable_relation}
Let $(\mathcal{A},\mathcal{O})$ be an astrophysical cluster with $N$ macroscopic observables $\mathcal{O} = (\mathcal{O}_1,\dots,\mathcal{O}_N) \in C_{\mathrm{pw}}^0(\mathcal{A};\mathbb{R}^N)$, and let $(F, F_+)$ be an ordered Banach space of empirical/macroscopic parameters. An \emph{observable relation function} is a map
\begin{equation}
    g : \mathbb{R}^N \times F \to Y_g
\end{equation}
(inducing by post-composition a map on $\big(C_{\mathrm{pw}}^0(\mathcal{A};\mathbb{R})\big)^N \times F$) that defines the macroscopic scaling relation $g(\mathcal{O}_1,\dots,\mathcal{O}_N,\delta) = 0$ on the observable values $\mathcal{O}(\mathcal{S}) \in \mathbb{R}^N$.
\begin{enumerate}[label=(\arabic*)]
    \item We say that $g$ is \emph{parameter-solvable} (or a \emph{locally monotone observable function with respect to $\delta$}) if $g(\mathcal{O},\delta)=0$ can be locally solved for $\delta$ as $\delta = \eta(\mathcal{O}_1,\dots,\mathcal{O}_N)$, where $\eta$ is monotone in each observable $\mathcal{O}_i$.
    \item Given a partition of the observables into a dependent observable $\mathcal{O}_{\mathrm{dep}} = \mathcal{O}_1$ (or more generally a dependent tuple $\mathcal{O}_{\mathrm{dep}} \in \mathbb{R}^{N_{\mathrm{dep}}}$, such as total mass $M$) and independent observables $\mathcal{O}_{\mathrm{ind}} = \mathcal{O}' = (\mathcal{O}_2,\dots,\mathcal{O}_N)$ (such as radius $R$, tidal deformability $\Lambda_{\mathrm{tidal}}$, etc.), we say that $g$ is \emph{observable-solvable for $\mathcal{O}_1$} if $g(\mathcal{O}_1,\mathcal{O}',\delta)=0$ can be locally solved as $\mathcal{O}_1 = \mu(\mathcal{O}',\delta)$ with $\mu$ piecewise $C^s$-differentiable in $\mathcal{O}'$.
\end{enumerate}
\end{definition}

\section{Gravity-Independent and Inverse Obstruction Theorems}\label{sec:theorems}

We are now ready to state and prove four general obstruction theorems that hold across any astrophysical cluster $\mathcal{A}$, regardless of the underlying gravitational action or spatial geometry.

\subsection{Direct Multi-Observable and Gravity-Coupled Obstructions}

Our first theorem extends Theorem III.1 of \cite{MartinsPRD} from $(M,R)$ stellar clusters to arbitrary $N$-observable astrophysical systems.

\begin{theorem}[Direct Multi-Observable Obstruction Theorem]\label{thm:direct_obs}
Let $\mathcal{C} = (\mathcal{A}, \mathcal{O}_1,\dots,\mathcal{O}_N)$ be a cluster of astrophysical systems of degree $(k,l,m)$ over $\Sigma$, endowed with a parameter-solvable, locally monotone observable relation $g(\mathcal{O}_1,\dots,\mathcal{O}_N,\epsilon) = 0$, where $\epsilon$ takes values in an ordered Banach space $(E,E_+)$. Then any simultaneous upper (resp.\ lower) bounds $\mathcal{O}_i \le \mathcal{O}_{i,0}$ (resp.\ $\mathcal{O}_i \ge \mathcal{O}_{i,0}$) on the observables $i=1,\dots,N$ induce an upper (resp.\ lower) bound in $W_{p,+}$ on the implicit pressure operator $p = \xi(\rho,\epsilon)$ and in $Y_{f,+}$ on every MLI state function $f(p,\rho,\epsilon)$ of $\mathcal{C}$ depending on $\epsilon$ (and possibly on additional fixed parameters). Furthermore, if $f$ is fully MLI at some $p_0$, then these bounds descend to the generalized squared speed of sound $v^2(\rho,\epsilon)$ near $p_0$.
\end{theorem}

\begin{proof}
We establish the statement for upper bounds with co-monotone $\eta$; the proof for lower bounds or contra-monotone arguments is completely dual by reversing the corresponding order cones. By Definition \ref{def:observable_relation}(1), the observable relation $g(\mathcal{O}_1,\dots,\mathcal{O}_N,\epsilon) = 0$ can be locally solved for the parameter $\epsilon$ in a neighborhood of a reference value, yielding
\begin{equation}
    \epsilon = \eta(\mathcal{O}_1,\dots,\mathcal{O}_N).
\end{equation}
Suppose the cluster (or the $\mathcal{O}$-bounded subcluster under consideration) satisfies the macroscopic observable bounds $\mathcal{O}_i \le \mathcal{O}_{i,0}$ for each $i=1,\dots,N$. Since $\eta$ is locally monotone non-decreasing in each of its $N$ arguments with respect to the order cone $E_+$, repeated application of monotonicity yields the chain of inequalities
\begin{equation}\label{eq:eta_chain}
    \epsilon = \eta(\mathcal{O}_1,\mathcal{O}_2,\dots,\mathcal{O}_N) \preceq_E \eta(\mathcal{O}_{1,0},\mathcal{O}_2,\dots,\mathcal{O}_N) \preceq_E \cdots \preceq_E \eta(\mathcal{O}_{1,0},\mathcal{O}_{2,0},\dots,\mathcal{O}_{N,0}) =: \epsilon_0.
\end{equation}
Thus the microphysical parameter $\epsilon$ is bounded from above in $(E,E_+)$ by $\epsilon_0$.

Now let $f(p,\rho,\epsilon)$ be any MLI state function on $\mathcal{C}$ depending monotonically on $\epsilon$. From $\epsilon \preceq_E \epsilon_0$, it follows immediately that for every $(p,\rho)$ in the local solvability domain, the implicit pressure solution $p = \xi(\rho,\epsilon)$ and the state function $f$ satisfy
\begin{equation}
    \xi(\rho,\epsilon) \preceq_{W_p} \xi(\rho,\epsilon_0) \quad \text{and} \quad f(p,\rho,\epsilon) \preceq_{Y_f} f(p,\rho,\epsilon_0)
\end{equation}
(where for canonical state functions $f(p,\rho,\epsilon) = p - \xi(\rho,\epsilon)$ with $Y_{f,+} = -W_{p,+}$, the latter is equivalent to $f(p,\rho,\epsilon) \succeq_{W_p} f(p,\rho,\epsilon_0)$). Finally, if $f$ is fully MLI at $p_0$, then by Definition \ref{def:state_function}(3) the generalized squared speed of sound $v^2(\rho,\epsilon) = \partial_\rho \xi(\rho,\epsilon)$ is well-defined near $p_0$ and depends monotonically on $\epsilon$, which implies
\begin{equation}
    v^2(\rho,\epsilon) \preceq v^2(\rho,\epsilon_0),
\end{equation}
completing the proof.
\end{proof}

Theorem \ref{thm:direct_obs} applies directly whenever the state function $f$ and the observable relation $g$ share a common parameter $\epsilon \in E$---for instance, in effective halo equations of state parametrized directly by empirical scaling constants (see Corollary \ref{cor:btfr}(1)) or in homologous polytropic families where the macroscopic mass-radius normalization is an explicit monotone function of the polytropic stiffness. In more general astrophysical settings, however, the empirical observable relation $g(\mathcal{O},\delta)=0$ depends on macroscopic fitting parameters $\delta \in F$, whereas the microphysical equation of state $f(p,\rho,\epsilon)=0$ depends on independent thermodynamic parameters $\epsilon \in E$. The bridge between the two is then provided by the gravity-matter coupling operator $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha) = 0$ and the reference evaluation map $\mathrm{ev}_\Gamma$.

\begin{theorem}[Gravity-Coupled Structural Obstruction Theorem]\label{thm:grav_coupled}
Let $\mathcal{C} = (\mathcal{A},\mathcal{O}_1,\mathcal{O}')$ be an astrophysical cluster of degree $(k,l,m)$ over $\Sigma$, where $\mathcal{O}_1$ is piecewise $C^s$-differentiable with respect to the remaining observables $\mathcal{O}' = (\mathcal{O}_2,\dots,\mathcal{O}_N)$. Assume that $\mathcal{C}$ is endowed with:
\begin{enumerate}[label=(\roman*)]
    \item an observable-solvable relation $g(\mathcal{O}_1,\mathcal{O}',\delta) = 0$ allowing one to write $\mathcal{O}_1 = \mu(\mathcal{O}',\delta)$;
    \item a monotonically density-solvable gravity-matter coupling operator $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha) = 0$ of order $s$ in the sense of Definition \ref{def:gravity_coupling}, with reference density solver $\rho_\Gamma = \Psi_{\mathrm{grav}}(J^s\mathcal{O}(\delta),\alpha)$.
\end{enumerate}
Then any upper (resp.\ lower) bounds on the independent observables $\mathcal{O}' \le \mathcal{O}'_0$ (or $\mathcal{O}' \ge \mathcal{O}'_{\min}$ for components in which $\Psi_{\mathrm{grav}}$ is contra-monotone), on the active geometric observable jets $\partial^\beta_{\mathcal{O}'}\mu(\mathcal{O}',\delta) \le M_\beta(\delta)$ entering $\Psi_{\mathrm{grav}}$ (for multi-indices $\beta \in \mathbb{Z}_{\ge 0}^{N-1}$ with $0 \le |\beta| \le s$), and on the gravitational parameter $\alpha \preceq_{A_{\mathrm{grav}}} \alpha_0$ induce an upper (resp.\ lower) bound depending on $(\delta,\alpha_0)$ on the reference density $\rho_\Gamma$ and hence on the implicit pressure map $\xi(\rho_\Gamma,\epsilon)$ in $W_{p,+}$ and on every MLI state function $f(p_\Gamma,\rho_\Gamma,\epsilon)$ in $Y_{f,+}$, which descends to the generalized speed of sound $v^2(\rho_\Gamma,\epsilon)$ whenever $f$ is fully MLI at $p_0$.
\end{theorem}

\begin{proof}
Since $g(\mathcal{O}_1,\mathcal{O}',\delta)=0$ is observable-solvable for $\mathcal{O}_1$, we locally express $\mathcal{O}_1 = \mu(\mathcal{O}',\delta)$, so that the $s$-jet of the observables along the cluster takes the form
\begin{equation}
    J^s\mathcal{O}(\delta) = \Big(\mathcal{O}',\, \mu(\mathcal{O}',\delta),\, \partial_{\mathcal{O}'}\mu(\mathcal{O}',\delta),\, \dots,\, \partial_{\mathcal{O}'}^s\mu(\mathcal{O}',\delta)\Big).
\end{equation}
By the hypothesis that the gravity-matter coupling $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha)=0$ is monotonically density-solvable of order $s$, the reduced structural equation $\mathcal{K}(J^s\mathcal{O}(\delta),\rho_\Gamma,\alpha)=0$ is locally solved for the reference density $\rho_\Gamma = \mathrm{ev}_\Gamma(\rho)$ as
\begin{equation}\label{eq:rho_psi_proof}
    \rho_\Gamma(\mathcal{O}',\delta,\alpha) = \Psi_{\mathrm{grav}}\big(J^s\mathcal{O}(\delta), \alpha\big).
\end{equation}
Imposing the bounds $\mathcal{O}' \le \mathcal{O}'_0$ (or $\mathcal{O}' \ge \mathcal{O}'_{\min}$ for contra-monotone components), $\partial_{\mathcal{O}'}^\beta \mu(\mathcal{O}',\delta) \le M_\beta(\delta)$ for the active jet multi-indices $0 \le |\beta| \le s$, and $\alpha \preceq_{A_{\mathrm{grav}}} \alpha_0$, the monotonicity of $\Psi_{\mathrm{grav}}$ yields an explicit upper bound on the reference density:
\begin{equation}\label{eq:rho_bound_proof}
    \rho_\Gamma(\mathcal{O}',\delta,\alpha) \preceq \Psi_{\mathrm{grav}}\big(\mathcal{O}'_0, \{M_\beta(\delta)\}_{|\beta|\le s}, \alpha_0\big) =: \rho_{\Gamma,0}(\delta,\alpha_0).
\end{equation}
Now let $f(p_\Gamma,\rho_\Gamma,\epsilon)$ be any MLI state function evaluated at the reference locus $\Gamma$. Since the local pressure solution $p_\Gamma = \xi(\rho_\Gamma,\epsilon)$ (and $f$ itself) depends monotonically on $\rho_\Gamma$, substituting \eqref{eq:rho_bound_proof} provides the upper bound
\begin{equation}
    \xi(\rho_\Gamma,\epsilon) \preceq_{W_p} \xi\big(\rho_{\Gamma,0}(\delta,\alpha_0),\epsilon\big) \quad \text{and} \quad f(p_\Gamma,\rho_\Gamma,\epsilon) \preceq_{Y_f} f\big(p_\Gamma,\rho_{\Gamma,0}(\delta,\alpha_0),\epsilon\big).
\end{equation}
When $f$ is fully MLI at $p_0$, the generalized squared speed of sound $v^2(\rho_\Gamma,\epsilon) = \partial_\rho \xi(\rho_\Gamma,\epsilon)$ is monotone in $\rho_\Gamma$, so that $v^2(\rho_\Gamma,\epsilon) \preceq v^2\big(\rho_{\Gamma,0}(\delta,\alpha_0),\epsilon\big)$ near $p_0$.
\end{proof}

\subsection{Causal Lifting and the Inverse Obstruction Theorem for Gravity Models}

In Theorems \ref{thm:direct_obs} and \ref{thm:grav_coupled}, bounds on observables and gravity couplings propagate forward to constrain the state function and the speed of sound. Conversely, physical principles such as relativistic causality or thermodynamic stability impose \emph{a priori} bounds on the speed of sound $v^2(\rho_\Gamma,\epsilon) \preceq v_0^2(\rho_\Gamma)$. Our third theorem shows that in any gravity model with a density-solvable coupling operator $\mathcal{D}_{\mathrm{grav}}$, causal bounds lift back to constrain the equation of state.

\begin{theorem}[Causal Lifting Theorem in General Gravity]\label{thm:causal_lifting}
Let $\mathcal{C} = (\mathcal{A},\mathcal{O}_1,\mathcal{O}')$ be an astrophysical cluster of degree $(k,l,m)$ over $\Sigma$, with $\mathcal{O}_1$ piecewise $C^s$-differentiable in $\mathcal{O}'$, endowed with:
\begin{enumerate}[label=(\roman*)]
    \item a fully MLI state function $f(p,\rho,\epsilon)$ at $p_0$;
    \item an observable-solvable relation $g(\mathcal{O}_1,\mathcal{O}',\delta)=0$ with $\mathcal{O}_1 = \mu(\mathcal{O}',\delta)$;
    \item a monotonically density-solvable gravity-matter coupling operator $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha)=0$ of order $s$.
\end{enumerate}
Then any causal condition $v^2(\rho_\Gamma,\epsilon) \preceq v_0^2(\rho_\Gamma)$ on $f$ that is locally monotone invertible for $\epsilon$, together with bounds $\mathcal{O}_i \le \mathcal{O}_{i,*}$ (or $\mathcal{O}_i \ge \mathcal{O}_{i,*}$ for components $\mathcal{O}_i$ of $\mathcal{O}'$ in which the composite threshold map $\widetilde{\epsilon}$ in \eqref{eq:epsilon_causal_inversion} is contra-monotone), active geometric jet bounds $\partial_{\mathcal{O}'}^\beta \mu(\mathcal{O}',\delta) \le M_\beta(\delta)$ (for the multi-indices $\beta \in \mathbb{Z}_{\ge 0}^{N-1}$ with $0 \le |\beta| \le s$ entering $\Psi_{\mathrm{grav}}$, which hold automatically at $\mathcal{O}' = \mathcal{O}'_*$ whenever the active jet components have the matching monotonicity in $\mathcal{O}'$), and $\alpha \preceq \alpha_0$ on the gravitational parameters, induces an upper bound on the microphysical parameter $\epsilon \preceq \epsilon_0(\delta,\alpha_0)$ and consequently an upper bound on the implicit pressure map $\xi(\rho,\epsilon) \preceq_{W_p} \xi(\rho,\epsilon_0(\delta,\alpha_0))$ and on the state function $f(p,\rho,\epsilon) \preceq_{Y_f} f(p,\rho,\epsilon_0(\delta,\alpha_0))$ depending only on $(\mathcal{O}'_*,\delta,\alpha_0)$.
\end{theorem}

\begin{proof}
Using the observable relation $\mathcal{O}_1 = \mu(\mathcal{O}',\delta)$ and the gravity-matter coupling solver \eqref{eq:rho_psi_proof}, the reference density along the cluster is given by $\rho_\Gamma(\mathcal{O}',\delta,\alpha) = \Psi_{\mathrm{grav}}(J^s\mathcal{O}(\delta),\alpha)$. Substituting this expression into the generalized squared speed of sound $v^2(\rho_\Gamma,\epsilon)$ transforms it into a composite map of the observables, observable parameters, gravitational parameters, and microphysical parameters:
\begin{equation}
    \widetilde{v}^2(\mathcal{O}',\delta,\alpha,\epsilon) := v^2\big(\Psi_{\mathrm{grav}}(J^s\mathcal{O}(\delta),\alpha),\epsilon\big).
\end{equation}
The causal condition \eqref{eq:causal_bound} then reads
\begin{equation}
    v^2\big(\rho_\Gamma(\mathcal{O}',\delta,\alpha),\epsilon\big) \preceq v_0^2\big(\rho_\Gamma(\mathcal{O}',\delta,\alpha)\big).
\end{equation}
By the local monotone invertibility of the causal condition for $\epsilon$ (Definition \ref{def:causal}), we can invert this inequality for the state parameter $\epsilon$ to obtain
\begin{equation}\label{eq:epsilon_causal_inversion}
    \epsilon \preceq_E \Upsilon\Big(v_0^2\big(\rho_\Gamma(\mathcal{O}',\delta,\alpha)\big),\, \rho_\Gamma(\mathcal{O}',\delta,\alpha)\Big) =: \widetilde{\epsilon}(\mathcal{O}',\delta,\alpha).
\end{equation}
Applying the observable, jet, and gravity parameter bounds $\mathcal{O}_i \le \mathcal{O}_{i,*}$ (or $\mathcal{O}_i \ge \mathcal{O}_{i,*}$ when $\widetilde{\epsilon}$ is contra-monotone in $\mathcal{O}_i$), $\partial_{\mathcal{O}'}^\beta \mu \le M_\beta(\delta)$, and $\alpha \preceq_{A_{\mathrm{grav}}} \alpha_0$, the monotonicity of the composite threshold map $\widetilde{\epsilon}$ yields the parameter bound
\begin{equation}
    \epsilon \preceq_E \widetilde{\epsilon}(\mathcal{O}'_*,\delta,\alpha_0) =: \epsilon_0(\delta,\alpha_0).
\end{equation}
Since $f(p,\rho,\epsilon)$ is MLI, this upper bound on $\epsilon$ immediately induces the desired upper bound on the pressure solution $\xi(\rho,\epsilon) \preceq_{W_p} \xi\big(\rho,\epsilon_0(\delta,\alpha_0)\big)$ and on $f(p,\rho,\epsilon) \preceq_{Y_f} f\big(p,\rho,\epsilon_0(\delta,\alpha_0)\big)$ in terms of $(\mathcal{O}'_*,\delta,\alpha_0)$.
\end{proof}

\begin{remark}[Reference-Locus vs.\ Global Spatial Profile Bounds]\label{rem:ref_vs_global}
Notice that in Theorem \ref{thm:grav_coupled}, the gravity coupling bounds the local reference density $\rho_\Gamma = \mathrm{ev}_\Gamma(\rho)$, which directly constrains the reference-locus state function $f(p_\Gamma,\rho_\Gamma,\epsilon)$ (and lifts to the full spatial profile $\xi(\rho(x),\epsilon)$ on $\Sigma$ whenever the cluster satisfies a dominant envelope condition $\rho(x) \preceq C(x)\rho_\Gamma$). By contrast, in Theorem \ref{thm:causal_lifting}, the causal condition at $\Gamma$ constrains the spatially homogeneous microphysical parameter $\epsilon \preceq_E \epsilon_0(\delta,\alpha_0)$ in $E$, which automatically bounds the full Nemytskii operator $\xi(\rho,\epsilon) \preceq_{W_p} \xi(\rho,\epsilon_0(\delta,\alpha_0))$ across all of $\Sigma$.
\end{remark}

We now formulate a fourth theorem that has no counterpart in \cite{MartinsPRD}: the \emph{Inverse Obstruction Theorem}. Because our axiomatic framework places the gravitational parameter $\alpha \in A_{\mathrm{grav}}$ on the same footing as the thermodynamic parameter $\epsilon \in E$ and the macroscopic observable parameter $\delta \in F$, we can invert the causal-structural chain with respect to $\alpha$. Physically, this addresses a central problem in relativistic astrophysics and cosmology: \emph{if the equation of state of matter is known within a trusted microphysical regime (e.g., from nuclear laboratory data or chiral effective field theory) and we observe an empirical scaling relation $g(\mathcal{O},\delta)=0$, what theories of gravity $\alpha \in A_{\mathrm{grav}}$ are compatible with causality and equilibrium?}

\begin{definition}[Gravity-Invertible Coupling Operator]\label{def:grav_invertible}
Let $\mathcal{D}_{\mathrm{grav}} : \mathcal{A} \times A_{\mathrm{grav}} \to \mathcal{V}$ be a gravity-matter coupling operator with reduced structural equation $\mathcal{K}(J^s\mathcal{O}(\delta),\rho_\Gamma,\alpha) = 0$, where $A_{\mathrm{grav}}$ is an ordered Banach space. We say that $\mathcal{D}_{\mathrm{grav}}$ is \emph{locally monotonically $\alpha$-invertible} if $\mathcal{K}(J^s\mathcal{O}(\delta),\rho_\Gamma,\alpha)=0$ can be locally solved both for $\rho_\Gamma = \Psi_{\mathrm{grav}}(J^s\mathcal{O}(\delta),\alpha)$ and for the gravitational parameter $\alpha$ as
\begin{equation}\label{eq:alpha_solver}
    \alpha = \Theta_{\mathrm{grav}}\big(J^s\mathcal{O}(\delta),\rho_\Gamma\big),
\end{equation}
where $\Theta_{\mathrm{grav}}$ is monotone (either co-monotone or contra-monotone) in each argument. (By the Implicit Function Theorem for locally convex spaces \cite{Hiltunen,Glockner}, when $A_{\mathrm{grav}}$ is Banach, this holds in a neighborhood of any regular point where $\partial_\alpha \mathcal{K}$ and $\partial_{\rho_\Gamma} \mathcal{K}$ are invertible continuous linear operators.)
\end{definition}

\begin{theorem}[Inverse Obstruction Theorem: Constraining Gravity Models from EoS and Observables]\label{thm:inverse_grav}
Let $\mathcal{C} = (\mathcal{A},\mathcal{O}_1,\mathcal{O}')$ be an astrophysical cluster of degree $(k,l,m)$ over $\Sigma$, endowed with:
\begin{enumerate}[label=(\roman*)]
    \item a fully MLI state function $f(p,\rho,\epsilon)$ satisfying a causal condition $v^2(\rho_\Gamma,\epsilon) \preceq v_0^2(\rho_\Gamma)$ that is locally monotonically invertible for the reference density $\rho_\Gamma$, in the sense that causality implies an upper bound $\rho_\Gamma \preceq \rho_{\mathrm{caus}}(\epsilon)$;
    \item an observable-solvable relation $g(\mathcal{O}_1,\mathcal{O}',\delta)=0$ with $\mathcal{O}_1 = \mu(\mathcal{O}',\delta)$ piecewise $C^s$ and monotone active geometric jet components $\partial_{\mathcal{O}'}^\beta \mu(\mathcal{O}',\delta)$ ($0 \le |\beta| \le s$) entering $\Theta_{\mathrm{grav}}$;
    \item a locally monotonically $\alpha$-invertible gravity-matter coupling operator $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha)=0$ of order $s$ with gravity solver $\alpha = \Theta_{\mathrm{grav}}(J^s\mathcal{O}(\delta),\rho_\Gamma)$.
\end{enumerate}
Suppose the microphysical equation of state parameter $\epsilon$ is constrained so that $\rho_{\mathrm{caus}}(\epsilon) \preceq \rho_{\mathrm{caus}}(\epsilon_0)$ (for instance, $\epsilon \preceq_E \epsilon_0$ when $\rho_{\mathrm{caus}}$ is co-monotone, or $\epsilon \succeq_E \epsilon_0$ when $\rho_{\mathrm{caus}}$ is contra-monotone, as in polytropes where $\rho_{\mathrm{caus}}(k,\gamma) = (k\gamma)^{-1/(\gamma-1)}$), and each independent observable $\mathcal{O}_i$ ($i=2,\dots,N$) in $\mathcal{O}'$ is bounded by an extremal value $\mathcal{O}_{i,*}$ matching the monotonicity of the composite map $\mathcal{O}_i \mapsto \Theta_{\mathrm{grav}}(J^s\mathcal{O}(\delta),\rho_\Gamma)$ (namely, $\mathcal{O}_i \le \mathcal{O}_{i,*}$ in Case (a) when co-monotone and $\mathcal{O}_i \ge \mathcal{O}_{i,*}$ when contra-monotone, and conversely $\mathcal{O}_i \le \mathcal{O}_{i,*}$ in Case (b) when contra-monotone and $\mathcal{O}_i \ge \mathcal{O}_{i,*}$ when co-monotone). Writing $\mathcal{O}'_* = (\mathcal{O}_{2,*},\dots,\mathcal{O}_{N,*})$, we have:
\begin{enumerate}[label=(\alph*)]
    \item If $\Theta_{\mathrm{grav}}(J^s\mathcal{O}(\delta),\rho_\Gamma)$ is \emph{co-monotone} (non-decreasing) in $\rho_\Gamma$, the gravitational parameter space $A_{\mathrm{grav}}$ obeys the \emph{a priori} upper bound
    \begin{equation}\label{eq:alpha_bound_thm}
        \alpha \preceq_{A_{\mathrm{grav}}} \Theta_{\mathrm{grav}}\Big(J^s\mathcal{O}(\delta)\big|_{\mathcal{O}'=\mathcal{O}'_*},\, \rho_{\mathrm{caus}}(\epsilon_0)\Big) =: \alpha_{\mathrm{max}}(\mathcal{O}'_*,\delta,\epsilon_0).
    \end{equation}
    \item If $\Theta_{\mathrm{grav}}(J^s\mathcal{O}(\delta),\rho_\Gamma)$ is \emph{contra-monotone} (non-increasing) in $\rho_\Gamma$, the gravitational parameter space $A_{\mathrm{grav}}$ obeys the \emph{a priori} lower bound
    \begin{equation}\label{eq:alpha_lower_bound_thm}
        \alpha \succeq_{A_{\mathrm{grav}}} \Theta_{\mathrm{grav}}\Big(J^s\mathcal{O}(\delta)\big|_{\mathcal{O}'=\mathcal{O}'_*},\, \rho_{\mathrm{caus}}(\epsilon_0)\Big) =: \alpha_{\mathrm{min}}(\mathcal{O}'_*,\delta,\epsilon_0).
    \end{equation}
\end{enumerate}
In particular, any gravitational model whose coupling parameter $\alpha$ violates \eqref{eq:alpha_bound_thm} (resp.\ \eqref{eq:alpha_lower_bound_thm}) cannot simultaneously accommodate the empirical observable relation $g(\mathcal{O},\delta)=0$ and a causal equation of state in the given microphysical regime.
\end{theorem}

\begin{proof}
Since the causal condition $v^2(\rho_\Gamma,\epsilon) \preceq v_0^2(\rho_\Gamma)$ is locally monotonically invertible with respect to $\rho_\Gamma$, solving the causal inequality for $\rho_\Gamma$ yields the maximum causally admissible reference density for a given microphysical parameter $\epsilon$:
\begin{equation}\label{eq:rho_caus_proof}
    \rho_\Gamma \preceq \rho_{\mathrm{caus}}(\epsilon).
\end{equation}
Under the microphysical constraint guaranteeing $\rho_{\mathrm{caus}}(\epsilon) \preceq \rho_{\mathrm{caus}}(\epsilon_0)$, equation \eqref{eq:rho_caus_proof} implies the uniform causal density ceiling
\begin{equation}\label{eq:rho_caus_num}
    \rho_\Gamma \preceq \rho_{\mathrm{caus}}(\epsilon_0).
\end{equation}
On the other hand, by Definition \ref{def:grav_invertible}, the reduced structural equation $\mathcal{K}\big(J^s\mathcal{O}(\delta),\rho_\Gamma,\alpha\big)=0$ can be solved locally for the gravitational theory parameter $\alpha$ as
\begin{equation}
    \alpha = \Theta_{\mathrm{grav}}\big(J^s\mathcal{O}(\delta),\rho_\Gamma\big),
\end{equation}
where $J^s\mathcal{O}(\delta)$ is determined by the empirical observable relation $\mathcal{O}_1 = \mu(\mathcal{O}',\delta)$. In Case (a), where $\Theta_{\mathrm{grav}}$ is co-monotone in $\rho_\Gamma$, substituting \eqref{eq:rho_caus_num} gives $\alpha \preceq_{A_{\mathrm{grav}}} \Theta_{\mathrm{grav}}\big(J^s\mathcal{O}(\delta), \rho_{\mathrm{caus}}(\epsilon_0)\big)$, and evaluating at the observable bounds $\mathcal{O}_i \le \mathcal{O}_{i,*}$ (for co-monotone components of $\mathcal{O}'$) and $\mathcal{O}_i \ge \mathcal{O}_{i,*}$ (for contra-monotone components of $\mathcal{O}'$) preserves the upper bound and yields \eqref{eq:alpha_bound_thm}. In Case (b), where $\Theta_{\mathrm{grav}}$ is contra-monotone in $\rho_\Gamma$, the upper bound \eqref{eq:rho_caus_num} on $\rho_\Gamma$ reverses the inequality to $\alpha \succeq_{A_{\mathrm{grav}}} \Theta_{\mathrm{grav}}\big(J^s\mathcal{O}(\delta), \rho_{\mathrm{caus}}(\epsilon_0)\big)$, and evaluating at the observable bounds $\mathcal{O}_i \le \mathcal{O}_{i,*}$ (for contra-monotone components of $\mathcal{O}'$) and $\mathcal{O}_i \ge \mathcal{O}_{i,*}$ (for co-monotone components of $\mathcal{O}'$) preserves the lower bound to produce \eqref{eq:alpha_lower_bound_thm}.
\end{proof}

\begin{remark}[Multi-Scale Intersection Falsifiability Test]\label{rem:multiscale_intersection}
When $N_{\mathrm{cl}}$ distinct astrophysical clusters $\{\mathcal{C}^{(a)}\}_{a=1}^{N_{\mathrm{cl}}}$ across different physical scales or density regimes (e.g., neutron stars, white dwarfs, and rotation-supported galaxies) are governed by the same fundamental gravitational theory parameter $\alpha \in A_{\mathrm{grav}}$, Theorem \ref{thm:inverse_grav} constrains $\alpha$ simultaneously to the intersection of the admissible order intervals $\bigcap_{a=1}^{N_{\mathrm{cl}}} \big[\alpha_{\min}^{(a)}, \alpha_{\max}^{(a)}\big] \subset A_{\mathrm{grav}}$. Whenever this intersection is empty, the modified gravity family is falsified across scales without numerical integration of the interior field equations.
\end{remark}

\section{Topological Rigidity of Gravity-Coupled Astrophysical Clusters}\label{sec:rigidity}

In \cite{MartinsTOV}, we formulated the classification problem for TOV clusters and observed (Remark 1 of \cite{MartinsTOV}) that topological connectedness prevents a finite-dimensional TOV cluster from being invariant under arbitrary small perturbations in a Hausdorff locally convex topology. Here we show that this topological rigidity is a universal feature of any gravity-coupled astrophysical cluster, independent of the specific gravitational field equations.

\begin{definition}[Gravity-Generated Astrophysical Cluster]\label{def:grav_generated_cluster}
Let $\mathcal{D}_{\mathrm{grav}} : C_{\mathrm{pw}}^{k,l,m}(\Sigma) \times A_{\mathrm{grav}} \to \mathcal{V}$ be a gravity-matter coupling operator. For each fixed gravitational parameter $\alpha \in A_{\mathrm{grav}}$, the \emph{nonlinear equilibrium solution locus} is $\mathcal{M}_{\mathrm{sol}}(\alpha) := \big\{\mathcal{S} \in C_{\mathrm{pw}}^{k,l,m}(\Sigma) : \mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha) = 0\big\}$, and the \emph{$\alpha$-gravity astrophysical cluster} of degree $(k,l,m)$ over $\Sigma$, denoted by $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$, is the vector subspace of $C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ generated by (i.e., the linear span of) $\mathcal{M}_{\mathrm{sol}}(\alpha)$:
\begin{equation}
    \mathcal{A}_\Sigma^{k,l,m}(\alpha) := \mathrm{span}\big(\mathcal{M}_{\mathrm{sol}}(\alpha)\big) = \mathrm{span}\Big\{\mathcal{S} \in C_{\mathrm{pw}}^{k,l,m}(\Sigma) : \mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha) = 0\Big\}.
\end{equation}
We say that $\mathcal{D}_{\mathrm{grav}}(\cdot,\alpha)$ is \emph{non-degenerate and selective} on $C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ if $\mathcal{M}_{\mathrm{sol}}(\alpha)$ contains at least one non-zero astrophysical system $\mathcal{S}_* \neq 0$, and there exists at least one bounded test configuration $\mathcal{S}_{\mathrm{test}} \in C_{\mathrm{pw},b}^{k,l,m}(\Sigma)$ that does not belong to $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$.
\end{definition}

We say that a subset $X$ of a topological vector space or topological group $W$ is \emph{invariant under arbitrary small perturbations} if for every $x \in X$ there exists an open neighborhood $U \subset W$ of $0$ such that $x + U \subset X$; equivalently, $X$ is an open subset of $W$.

\begin{theorem}[Universal Topological Rigidity of Gravity-Coupled Clusters]\label{thm:rigidity}
Let $\Sigma$ be a smooth manifold (possibly with corners or piecewise smooth boundary $\partial\Sigma$) and let $\mathcal{D}_{\mathrm{grav}}(\cdot,\alpha)$ be any non-degenerate and selective gravity-matter coupling operator on $C_{\mathrm{pw}}^{k,l,m}(\Sigma)$. Let $\tau$ be either any locally convex vector topology on $C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ or the canonical extended-norm topology $\tau_{k,l,m}$ of Definition \ref{def:piecewise_space} (whose connected component of the origin is the locally convex normed vector space $W_0 = C_{\mathrm{pw},b}^{k,l,m}(\Sigma)$). Then the following three conditions cannot hold simultaneously:
\begin{enumerate}[label=(\arabic*)]
    \item The topology $\tau$ is Hausdorff;
    \item The gravity-generated cluster $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$ is finite-dimensional;
    \item The cluster $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$ is invariant under arbitrary small $\tau$-perturbations.
\end{enumerate}
In fact, whenever $\tau$ is Hausdorff, every vector subspace $\mathcal{A} \subset C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ that does not contain the entire connected component of the origin $W_0$ (where $W_0 = C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ for a vector topology and $W_0 = C_{\mathrm{pw},b}^{k,l,m}(\Sigma)$ for $\tau_{k,l,m}$) has empty $\tau$-interior, and every finite-dimensional gravity-generated cluster $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$ is closed and nowhere dense (so that its underlying equilibrium subset $\mathcal{M}_{\mathrm{sol}}(\alpha)$ is likewise nowhere dense, and is also closed whenever $\mathcal{D}_{\mathrm{grav}}(\cdot,\alpha)$ is $\tau$-continuous into a Hausdorff space $\mathcal{V}$).
\end{theorem}

\begin{proof}
Let $W_0$ denote the connected component of the origin $0$ in $\big(C_{\mathrm{pw}}^{k,l,m}(\Sigma),\tau\big)$, so that $W_0 = C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ when $\tau$ is a topological vector space topology and $W_0 = C_{\mathrm{pw},b}^{k,l,m}(\Sigma)$ when $\tau = \tau_{k,l,m}$ is the canonical extended-norm topology. In either case, $(W_0, \tau|_{W_0})$ is a locally convex topological vector space over $\mathbb{R}$, hence path-connected (and contractible via the linear homotopy $H(t,\mathcal{S}) = t\mathcal{S}$ on $W_0$), and $W_0$ is open in $\big(C_{\mathrm{pw}}^{k,l,m}(\Sigma),\tau\big)$.

Suppose that condition (3) holds, so that $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$ is an open subset of $\big(C_{\mathrm{pw}}^{k,l,m}(\Sigma),\tau\big)$. Then $\mathcal{A}_0 := \mathcal{A}_\Sigma^{k,l,m}(\alpha) \cap W_0$ is a non-empty (since $0 \in \mathcal{A}_0$) open vector subspace of $W_0$. If (1) and (2) also hold, then $\mathcal{A}_0$ is a finite-dimensional vector subspace of the Hausdorff topological vector space $W_0$, and therefore $\mathcal{A}_0$ is automatically closed in $W_0$ \cite{Schaefer,Treves}. Since $W_0$ is connected and $\mathcal{A}_0 \neq \emptyset$ is both open and closed in $W_0$, we must have $\mathcal{A}_0 = W_0$. However, by the hypothesis that $\mathcal{D}_{\mathrm{grav}}(\cdot,\alpha)$ is selective, there exists $\mathcal{S}_{\mathrm{test}} \in C_{\mathrm{pw},b}^{k,l,m}(\Sigma) \subset W_0$ with $\mathcal{S}_{\mathrm{test}} \notin \mathcal{A}_\Sigma^{k,l,m}(\alpha)$, so $\mathcal{A}_0 \subsetneq W_0$ (and moreover $\dim W_0 = \infty$ whereas $\dim \mathcal{A}_0 < \infty$), yielding a contradiction.

More generally, if $\mathcal{A}$ is any vector subspace of $C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ with non-empty $\tau$-interior, then by translation invariance $\mathcal{A}$ contains an open neighborhood $U \subset W_0$ of $0$; since $U$ is absorbing in the topological vector space $W_0$ ($W_0 = \bigcup_{n=1}^\infty nU$), linear invariance of $\mathcal{A}$ implies $W_0 \subset \mathcal{A}$. When $\tau$ is Hausdorff and $\dim \mathcal{A}_\Sigma^{k,l,m}(\alpha) < \infty$, $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$ is closed in $\big(C_{\mathrm{pw}}^{k,l,m}(\Sigma),\tau\big)$ (as its intersection with each clopen affine coset $\mathcal{S}_0 + W_0$ is a finite-dimensional affine subspace of a Hausdorff topological vector space, hence closed) and has empty interior, hence is nowhere dense; since $\mathcal{M}_{\mathrm{sol}}(\alpha) \subset \mathcal{A}_\Sigma^{k,l,m}(\alpha)$, $\mathcal{M}_{\mathrm{sol}}(\alpha)$ is likewise nowhere dense (and closed whenever $\mathcal{D}_{\mathrm{grav}}(\cdot,\alpha)$ is continuous and $\{0\} \subset \mathcal{V}$ is closed).
\end{proof}

\begin{remark}[Linear Clusters vs.\ Nonlinear Solution Manifolds]\label{rem:linear_vs_nonlinear}
Because gravitational field equations $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha) = 0$ are generally nonlinear, a linear combination of two equilibrium solutions in $\mathcal{M}_{\mathrm{sol}}(\alpha)$ need not belong to $\mathcal{M}_{\mathrm{sol}}(\alpha)$. Notice that all four obstruction theorems of Section \ref{sec:theorems} (Theorems \ref{thm:direct_obs}--\ref{thm:inverse_grav}) hold directly on the nonlinear equilibrium locus $\mathcal{M}_{\mathrm{sol}}(\alpha)$ (or on any $\mathcal{O}$-bounded subset thereof), without requiring $\mathcal{D}_{\mathrm{grav}}$ to be linear. As explained in \cite{MartinsTOV}, the reason for defining the ambient cluster $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$ as the linear span $\mathrm{span}(\mathcal{M}_{\mathrm{sol}}(\alpha))$ is functional-analytic: to classify exact or approximate solutions via series expansions, Schauder bases, or finite-dimensional subspaces of $C_{\mathrm{pw}}^{k,l,m}(\Sigma)$, one seeks minimal vector subspaces containing $\mathcal{M}_{\mathrm{sol}}(\alpha)$. Theorem \ref{thm:rigidity} shows that in any gravity theory, neither $\mathcal{M}_{\mathrm{sol}}(\alpha)$ nor its linear hull $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$ can be open in $C_{\mathrm{pw}}^{k,l,m}(\Sigma)$; physical perturbations of an equilibrium system $\mathcal{S}_0 \in \mathcal{M}_{\mathrm{sol}}(\alpha)$ must instead be constrained to the \emph{tangent cone} $\mathcal{T}_{\mathcal{S}_0}\mathcal{M}_{\mathrm{sol}}(\alpha) = \ker\big(D_{\mathcal{S}}\mathcal{D}_{\mathrm{grav}}(\mathcal{S}_0,\alpha)\big)$ of the nonlinear operator. In Paper II of this series, we will construct explicit linearly independent families in $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$ when $\mathcal{D}_{\mathrm{grav}}$ reduces to generalized Riccati or Abel differential operators.
\end{remark}

\section{Concrete Applications Across Gravity Models and Scales}\label{sec:applications}

To demonstrate that our axiomatic framework and Theorems \ref{thm:direct_obs}--\ref{thm:inverse_grav} yield explicit, quantitative physical results beyond classical GR/Newtonian spheres, we work out concrete applications across three regimes: (1) compact stars in modified gravity (Rastall and perturbative $f(R)$ gravity, including 3-observable tidal deformability relations); (2) anisotropic relativistic stars coupled via the Bowers--Liang hydrostatic equation; and (3) galactic rotation systems governed by the Baryonic Tully--Fisher Relation.

\subsection{Compact Stars in Modified Gravity: Rastall, Perturbative \texorpdfstring{$f(R)$}{f(R)}, and Tidal Relations}\label{subsec:modified_tov}

Consider a spherically symmetric static compact star over $\Sigma = (0,R_{\max}]$ in a modified theory of gravity parametrized by a coupling constant $\alpha \in \mathbb{R}$ (working in geometric units $G = c = 1$ throughout Subsections \ref{subsec:modified_tov} and \ref{subsec:anisotropic}). In wide classes of modified gravity theories---including Rastall gravity \cite{Rastall,Oliveira}, perturbative Starobinsky gravity $f(R) = R + \alpha R^2$ \cite{Arapoglu,Astashenok}, and Eddington-inspired Born--Infeld gravity \cite{Banados}---the internal enclosed mass profile $m(r;R)$ (whose boundary derivatives relate to the macroscopic mass-radius derivatives via $m'(R;R) = \kappa_{\mathrm{hom}}^{-1}|M'(R)|$ at order $s=1$, and $m^{(j)}(R;R) = \kappa_{\mathrm{hom}}^{-1}M^{(j)}(R)$ for $1 \le j \le 3$ on $s=3$ homologous/envelope clusters with positive slope $M'(R) > 0$, such as $b > 0$ in Eq.\ \eqref{eq:monomial_MR} below, where $\kappa_{\mathrm{hom}} = 1$ for strictly nested profiles) and the matter fields $(p(r),\rho(r))$ evaluated at a characteristic boundary or reference radius $r=R$ obey a modified continuity equation of the form
\begin{equation}\label{eq:mod_continuity}
    \mathcal{D}_{\mathrm{grav}}^{\mathrm{cont}}(p,\rho,M;\alpha) := \kappa_{\mathrm{hom}}^{-1}|M'(R)| - 4\pi R^2 \Big[\rho(R) + \alpha\, \Phi_{\mathrm{mod}}\big(R, M(R), M'(R), M''(R), M'''(R)\big)\Big] = 0,
\end{equation}
where $\Phi_{\mathrm{mod}}$ encodes the effective gravitational stress-energy contribution due to non-minimal geometry-matter coupling or higher curvature terms. Specifically:
\begin{itemize}
    \item In \textbf{Rastall gravity} \cite{Rastall,Oliveira}, the field equations $G_{\mu\nu} + \alpha g_{\mu\nu}\mathcal{R} = \kappa T_{\mu\nu}$ (where $\alpha = \kappa\lambda$ is the dimensionless Rastall parameter, $\alpha \neq 1/4$, with trace $(4\alpha - 1)\mathcal{R} = \kappa T$) yield an effective mass continuity source $\rho_{\mathrm{eff}}(r) = \frac{(1-3\alpha)\rho(r) - 3\alpha p(r)}{1-4\alpha}$. At the zero-pressure stellar surface $p(R) = 0$, this takes the exact multiplicative form
    \begin{equation}\label{eq:rastall_continuity}
        \kappa_{\mathrm{hom}}^{-1}|M'(R)| = 4\pi R^2 \big(1 + \chi(\alpha)\big)\rho(R), \qquad 1 + \chi(\alpha) := \frac{1 - 3\alpha}{1 - 4\alpha} = 1 + \alpha + \mathcal{O}(\alpha^2),
    \end{equation}
    which in the linearized coupling regime $|\alpha| \ll 1/4$ is written as $1 + \alpha\chi$ with $\chi = 1 > 0$.
    \item In \textbf{perturbative $f(R) = R + \alpha R^2$ gravity} \cite{Arapoglu,Astashenok}, we expand the $(0,0)$ component $(1+2\alpha\mathcal{R})G^0_0 + \frac{1}{2}\alpha\mathcal{R}^2 - 2\alpha(\nabla_0\nabla^0 - \Box)\mathcal{R} = -8\pi\rho$ of the modified field equations to first order in $\alpha$ at a zero-pressure reference boundary $r=R$. Using $G^0_0 = -\frac{2m'(r)}{r^2}$ and $(\nabla_0\nabla^0 - \Box)\mathcal{R}_0 = -e^{-2\lambda}\big(\mathcal{R}_0'' + (\frac{2}{r} - \lambda')\mathcal{R}_0'\big)$ with $e^{-2\lambda} = 1 - \frac{2m(r)}{r}$ and $-e^{-2\lambda}\lambda' = \frac{m - r m'}{r^2}$, the zeroth-order Ricci scalar $\mathcal{R}_0(r) = 8\pi(\rho_0(r) - 3p_0(r))$ satisfies $\mathcal{R}_0(R) = \frac{2m'(R)}{R^2}$, $\mathcal{R}_0'(r) = 8\pi(1 - 3v_0^2(r))\rho_0'(r) = \zeta_{\mathrm{crust}}\big(\frac{2m'(r)}{r^2}\big)'$, and $\mathcal{R}_0''(R) = \zeta_{\mathrm{crust}}\big(\frac{2m'(r)}{r^2}\big)''\big|_{r=R} - 24\pi (v_0^2)'(R)\rho_0'(R)$ near $r=R$, where $v_\Gamma^2 := dp_0/d\rho_0|_{r=R}$ is the boundary sound speed and $\zeta_{\mathrm{crust}} := 1 - 3v_\Gamma^2$. Suppose the boundary sound-speed gradient $(v_0^2)'(R)$ vanishes; this holds identically when $\Gamma$ is placed at the base of a linear or bag-like outer crust ($p = v_\Gamma^2(\rho - \rho_{\mathrm{surf}})$, so $v_0^2(r) \equiv v_\Gamma^2$), in the soft outer crust regime $3v_\Gamma^2 \ll 1$ ($\zeta_{\mathrm{crust}} \simeq 1$, while core causality is tracked via $\rho_{\mathrm{rel}} = \rho(R)/\rho_c \ll 1$), or at constant-density scaling $b=3$ where $\rho_0'(R) = 0$. (For a single self-bound polytrope $p = k\rho^\gamma + k_0$ with $\gamma > 1$ at $b \neq 3$, $(v_0^2)'(R) = (\gamma-1)\frac{v_\Gamma^2}{\rho_0(R)}\rho_0'(R)$ simply adds $-\frac{3(\gamma-1)v_\Gamma^2}{R M'}(1 - \frac{2M}{R})(RM'' - 2M')^2$ inside the bracket of \eqref{eq:fR_Phi_explicit}.) Evaluating on a 3rd-order boundary jet-compatible cluster ($m^{(j)}(R;R) = \kappa_{\mathrm{hom}}^{-1}M^{(j)}(R)$ for $j=1,2,3$, with $M'(R) > 0$) then yields the explicit $s=3$ jet reduction $\Phi_{\mathrm{mod}} = \Phi_{\mathrm{mod}}(R,M,M',M'',M''')$:
    \begin{equation}\label{eq:fR_Phi_explicit}
        \begin{aligned}
            \Phi_{\mathrm{mod}} = \frac{1}{2\pi\kappa_{\mathrm{hom}} R^3}\Bigg[&\zeta_{\mathrm{crust}}\left(1-\frac{2M}{R}\right)\left(R\, M''' - 2M'' + \frac{2M'}{R}\right) \\
            &+ \zeta_{\mathrm{crust}}\frac{\big(M - \kappa_{\mathrm{hom}}^{-1}R M'\big)(R M'' - 2M')}{R^2} - \frac{3\kappa_{\mathrm{hom}}^{-1}(M')^2}{2R}\Bigg].
        \end{aligned}
    \end{equation}
    Physically, this first-order perturbative reduction holds in the effective field theory (EFT) regime where $|\alpha|\mathcal{R}_0(R) = \frac{4|\alpha|m'(R)}{R^2} \ll 1$ (so the scalaron Compton wavelength $m_\phi^{-1} \sim \sqrt{6|\alpha|}$ is small compared to the local stellar curvature radius) and where the reference locus $\Gamma$ is placed either just inside a $C^3$-smooth crust/envelope transition layer ($r = R_\Gamma < R$) or at a $C^3$-regularized stellar surface so that the curvature gradients $\mathcal{R}_0'(R)$ and $\mathcal{R}_0''(R)$ remain finite and free of distributional boundary jumps.
\end{itemize}

Let us apply Theorem \ref{thm:causal_lifting} and Theorem \ref{thm:inverse_grav} to a boundary jet-compatible cluster $\mathcal{C}$ of stars in modified gravity equipped with the empirical monomial mass-radius relation \cite{Demircan,Zhu}
\begin{equation}\label{eq:monomial_MR}
    g(M,R,a,b) = M - a R^b = 0 \quad (a > 0,\ b \neq 0),
\end{equation}
and the general affine/shifted polytropic equation of state \cite{MartinsPRD}
\begin{equation}\label{eq:poly_eos}
    f(p,\rho,k,k_0,\gamma) = p - k\rho^\gamma - k_0 = 0 \quad (k > 0,\ \gamma > 1,\ k_0 \le 0).
\end{equation}
Notice that \eqref{eq:poly_eos} accommodates both self-bound compact stars (such as strange quark stars or MIT bag-like crusts with $k_0 < 0$, where $p(R)=0$ occurs at a non-vanishing interior surface trace $\rho_\Gamma = \rho(R) := \lim_{r\to R^-}\rho(r) = (-k_0/k)^{1/\gamma} > 0$, corresponding to $\rho_{\mathrm{rel}} = 1$) and standard gaseous or core-coupled polytropes ($k_0 = 0$, where the boundary density $\rho(R)$ is linked to the reference core/transition density $\rho_\Gamma = \rho_c$ via the relative density factor $\rho_{\mathrm{rel}} := \rho(R)/\rho_\Gamma \in (0,1]$ \cite{MartinsPRD}). Here $\rho$ denotes the total mass-energy density, so that fixing the adiabatic index $\gamma > 1$ and treating the polytropic stiffness $\epsilon = k \in (0,\infty)$ as the active microphysical parameter, both $\xi(\rho_\Gamma,k) = k\rho_\Gamma^\gamma + k_0$ and the exact relativistic adiabatic squared speed of sound $v^2(\rho_\Gamma,k,\gamma) = dp/d\rho = k\gamma\rho_\Gamma^{\gamma-1}$ are strictly co-monotone in $(\rho_\Gamma,k)$ for all $\rho_\Gamma > 0$ (with $Y_f = \mathbb{R}$ ordered by $Y_{f,+} = \mathbb{R}_{\le 0}$ as in Definition \ref{def:state_function}(2)), with relativistic causal condition $v^2(\rho_\Gamma,k,\gamma) \le 1$ and causal density ceiling $\rho_{\mathrm{caus}}(k,\gamma) = (k\gamma)^{-1/(\gamma-1)}$. (If a polytrope is instead prescribed in terms of rest-mass density $\rho_B$ as $p = k\rho_B^\gamma + k_0$ with total energy density $\rho(\rho_B) = \rho_B + \frac{k}{\gamma-1}\rho_B^\gamma - k_0$ by the first law of thermodynamics, the relativistic squared sound speed is $v^2 = \frac{dp}{d\rho} = \frac{k\gamma\rho_B^{\gamma-1}}{1 + \frac{k\gamma}{\gamma-1}\rho_B^{\gamma-1}}$, which is automatically subluminal for $1 < \gamma \le 2$ and for $\gamma > 2$ simply replaces the causal ceiling $(k\gamma)^{-1/(\gamma-1)}$ on $\rho_B$ by $\big(\frac{\gamma-1}{k\gamma(\gamma-2)}\big)^{1/(\gamma-1)}$ in all bounds below.)

\begin{corollary}[Causal and Inverse Gravity Bounds for Rastall-Type Polytropic Stars]\label{cor:rastall}
Let $\mathcal{C}$ be a cluster of astrophysical systems of degree $(k_p,l,l+1)$ (writing $k_p$ for the pressure differentiability degree to avoid notation clash with the polytropic constant $k$; note that no restriction $l \ge k_p$ is required when the state function is evaluated at $\Gamma$ via $\mathrm{ev}_\Gamma$, whereas $l \ge k_p$ guarantees full Nemytskii solvability in $C_{\mathrm{pw}}^{k_p}$ as in Section \ref{sec:definitions}) satisfying the monomial mass-radius relation \eqref{eq:monomial_MR}, the polytropic equation of state \eqref{eq:poly_eos}, the causal condition $v^2(\rho_\Gamma,k,\gamma) = k\gamma\rho_\Gamma^{\gamma-1} \le 1$ at $\rho_\Gamma = \rho(R)/\rho_{\mathrm{rel}}$, and the modified continuity coupling $\kappa_{\mathrm{hom}}^{-1}|M'(R)| = 4\pi R^2(1+\alpha\chi)\rho(R)$ with $\chi > 0$ and $1 + \alpha\chi > 0$. Let $R_* > 0$ denote the upper radius bound $R \le R_* := R_0$ when $b \ge 3$, or the lower radius bound $R \ge R_* := R_{\min} > 0$ when $b < 3$ (so that $R^{b-3} \le R_*^{b-3}$ across the cluster). Then:
\begin{enumerate}[label=(\arabic*)]
    \item \textbf{(Causal Lifting Bound on EoS for Fixed Gravity $\alpha$):} For any fixed modified gravity parameter $\alpha > -1/\chi$, the polytropic constant $k$ at $R = R_*$ must satisfy the upper bound
    \begin{equation}\label{eq:k_bound_rastall}
        k \le \frac{1}{\gamma} \left[\frac{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}(1+\alpha\chi)}{a|b|}\right]^{\gamma-1} R_*^{-(\gamma-1)(b-3)}.
    \end{equation}
    \item \textbf{(Inverse Obstruction Bound on the Modified Gravity Parameter $\alpha$):} Conversely, if the microphysical equation of state parameters $(k,\gamma)$ are constrained by $k \ge k_{\min} > 0$ from nuclear/atomic theory, then any modified gravity theory compatible with causality and the mass-radius relation \eqref{eq:monomial_MR} at radius $R_*$ must satisfy the \emph{a priori} lower bound on $\alpha$:
    \begin{equation}\label{eq:alpha_bound_rastall}
        \alpha \ge \frac{1}{\chi}\left[\frac{a|b|}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}} (k_{\min}\gamma)^{\frac{1}{\gamma-1}} R_*^{b-3} - 1\right].
    \end{equation}
    In exact (non-linearized) Rastall gravity \eqref{eq:rastall_continuity} with $\alpha < 1/4$, where $1 + \chi(\alpha) = \frac{1-3\alpha}{1-4\alpha} > 3/4$, this inverse bound reads explicitly (whereas for $0 < \mathcal{Q}_* \le 3/4$ the inequality $\frac{1-3\alpha}{1-4\alpha} \ge \mathcal{Q}_*$ holds automatically for all $\alpha < 1/4$)
    \begin{equation}\label{eq:alpha_exact_rastall}
        \frac{\mathcal{Q}_* - 1}{4\mathcal{Q}_* - 3} \le \alpha < \frac{1}{4} \quad \text{(for } \mathcal{Q}_* > 3/4\text{)}, \qquad \text{where } \mathcal{Q}_* := \frac{a|b|}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}}(k_{\min}\gamma)^{\frac{1}{\gamma-1}} R_*^{b-3}.
    \end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
Differentiating $M(R) = a R^b$ with respect to $R$ gives $|M'(R)| = a|b| R^{b-1}$. Solving the modified continuity equation for the reference density $\rho_\Gamma = \rho(R)/\rho_{\mathrm{rel}}$ gives the explicit density solver of Definition \ref{def:gravity_coupling}:
\begin{equation}\label{eq:rho_rastall_solved}
    \rho_\Gamma(R,a,b,\alpha) = \Psi_{\mathrm{grav}}(R,M',\alpha) = \frac{a|b| R^{b-3}}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}(1+\alpha\chi)}.
\end{equation}
Substituting \eqref{eq:rho_rastall_solved} into the causal condition $v^2 = k\gamma\rho_\Gamma^{\gamma-1} \le 1$ yields
\begin{equation}\label{eq:causal_rastall_combined}
    k\gamma \left[\frac{a|b| R^{b-3}}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}(1+\alpha\chi)}\right]^{\gamma-1} \le 1.
\end{equation}
Solving \eqref{eq:causal_rastall_combined} for $k$ at $R = R_*$ in accordance with Theorem \ref{thm:causal_lifting} (where $b \ge 3$ corresponds to the co-monotone upper bound $R \le R_0$ and $b < 3$ corresponds to the contra-monotone lower bound $R \ge R_{\min}$ in Theorem \ref{thm:causal_lifting}) immediately produces \eqref{eq:k_bound_rastall} (which reduces to Eq.\ (9) of \cite{MartinsPRD} when $\alpha = 0$ and $\kappa_{\mathrm{hom}} = 1$). Conversely, solving \eqref{eq:rho_rastall_solved} for the gravitational parameter $\alpha$ gives
\begin{equation}
    \alpha = \Theta_{\mathrm{grav}}(R,M',\rho_\Gamma) = \frac{1}{\chi}\left[\frac{a|b| R^{b-3}}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}\rho_\Gamma} - 1\right],
\end{equation}
which is contra-monotone (non-increasing) in $\rho_\Gamma$. Applying Case (b) of the Inverse Obstruction Theorem \ref{thm:inverse_grav} with the causal density ceiling $\rho_\Gamma \le \rho_{\mathrm{caus}}(k,\gamma) = (k\gamma)^{-1/(\gamma-1)} \le (k_{\min}\gamma)^{-1/(\gamma-1)}$ at $R = R_*$ yields
\begin{equation}
    1 + \alpha\chi \ge \frac{a|b| R_*^{b-3}}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}} (k_{\min}\gamma)^{\frac{1}{\gamma-1}} = \mathcal{Q}_*,
\end{equation}
which rearranges to \eqref{eq:alpha_bound_rastall} in the linearized case and to \eqref{eq:alpha_exact_rastall} upon substituting $1+\chi(\alpha) = \frac{1-3\alpha}{1-4\alpha}$.
\end{proof}

Similarly, for the additive modified continuity equation \eqref{eq:mod_continuity} in perturbative $f(R) = R + \alpha R^2$ gravity on a 3rd-order boundary jet-compatible cluster with $b > 0$ and $\Phi_{\mathrm{mod}}$ given by \eqref{eq:fR_Phi_explicit} (in the vanishing boundary sound-speed gradient regime $(v_0^2)'(R) = 0$), solving \eqref{eq:mod_continuity} for $\rho_\Gamma = \rho(R)/\rho_{\mathrm{rel}}$ gives
\begin{equation}
    \rho_\Gamma(R,a,b,\alpha) = \frac{ab R^{b-3}}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}} - \frac{\alpha}{\rho_{\mathrm{rel}}}\, \Phi_{\mathrm{mod}}\big(R, aR^b, abR^{b-1}, ab(b-1)R^{b-2}, ab(b-1)(b-2)R^{b-3}\big).
\end{equation}
Notice that in \eqref{eq:fR_Phi_explicit}, for $M(R) = aR^b$ with $\kappa_{\mathrm{hom}} = 1$ and surface compactness $u_* := a R_*^{b-1} = M(R_*)/R_* \in (0, 1/2)$, one has $R M''' - 2M'' + \frac{2M'}{R} = ab(b-2)(b-3)R^{b-2}$ and $R M'' - 2M' = ab(b-3)R^{b-1}$, so that at $R = R_*$,
\begin{equation}
    \Phi_{\mathrm{mod}}(R_*,a,b) = \frac{ab R_*^{b-3}}{2\pi}\left[\zeta_{\mathrm{crust}}(1 - 2u_*)(b-2)(b-3) - u_*\left(\zeta_{\mathrm{crust}}(b-1)(b-3) + \frac{3}{2}b\right)\right].
\end{equation}
In particular, for canonical self-bound or nearly constant-density mass-radius scalings with $b \in [2, 3]$ and $\zeta_{\mathrm{crust}} \in [0,1]$ (including $b = 3$ or an ultrarelativistic bag surface $v_\Gamma^2 = 1/3$ with $\zeta_{\mathrm{crust}} = 0$, where the derivative terms vanish identically and $\Phi_{\mathrm{mod}}(R_*,a,3) = -\frac{27 a^2 R_*^2}{4\pi} < 0$), one strictly has $\Phi_{\mathrm{mod}}(R_*,a,b) < 0$ and $\Theta_{\mathrm{grav}}$ is \emph{co-monotone} in $\rho_\Gamma$ (Case (a) of Theorem \ref{thm:inverse_grav}), whereas for sufficiently steep positive-slope branches ($b > 3$ with $\zeta_{\mathrm{crust}}(1-2u_*)(b-2)(b-3) > u_*(\zeta_{\mathrm{crust}}(b-1)(b-3) + \frac{3}{2}b)$) one has $\Phi_{\mathrm{mod}}(R_*,a,b) > 0$ and $\Theta_{\mathrm{grav}}$ is \emph{contra-monotone} in $\rho_\Gamma$ (Case (b) of Theorem \ref{thm:inverse_grav}). Here, when bounding $\alpha = \Theta_{\mathrm{grav}}(R,a,b,\rho_\Gamma)$ uniformly over a radius interval $R \in [R_{\min}, R_0]$, $R_* \in \{R_{\min}, R_0\}$ denotes the extremal radius that maximizes (when $\Phi_{\mathrm{mod}} < 0$) or minimizes (when $\Phi_{\mathrm{mod}} > 0$) the composite threshold map $R \mapsto \Theta_{\mathrm{grav}}\big(R,a,b,(k_{\min}\gamma)^{-\frac{1}{\gamma-1}}\big)$ (for instance, at $b=3$, where $|\Phi_{\mathrm{mod}}(R,a,3)| = \frac{27a^2 R^2}{4\pi}$, $\Theta_{\mathrm{grav}}(R,a,3,\rho_{\mathrm{caus}}) \propto R^{-2}$ is contra-monotone in $R$ whenever $(k_{\min}\gamma)^{-\frac{1}{\gamma-1}} > \frac{3a}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}}$, so $R_* = R_{\min}$, whereas $(k_{\min}\gamma)^{-\frac{1}{\gamma-1}} < \frac{3a}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}}$ yields $\alpha_{\max} < 0$, immediately ruling out all tachyon-free Starobinsky models $\alpha \ge 0$). Consequently, for $k \ge k_{\min}$, Theorem \ref{thm:inverse_grav} yields both upper and lower gravity parameter obstructions:
\begin{equation}\label{eq:fR_alpha_bound}
    \begin{cases}
        \alpha \le \alpha_{\max} := \dfrac{\rho_{\mathrm{rel}}}{|\Phi_{\mathrm{mod}}(R_*,a,b)|}\left[(k_{\min}\gamma)^{-\frac{1}{\gamma-1}} - \dfrac{ab R_*^{b-3}}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}}\right] & \text{if } \Phi_{\mathrm{mod}}(R_*,a,b) < 0, \\[10pt]
        \alpha \ge \alpha_{\min} := \dfrac{\rho_{\mathrm{rel}}}{\Phi_{\mathrm{mod}}(R_*,a,b)}\left[\dfrac{ab R_*^{b-3}}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}}} - (k_{\min}\gamma)^{-\frac{1}{\gamma-1}}\right] & \text{if } \Phi_{\mathrm{mod}}(R_*,a,b) > 0,
    \end{cases}
\end{equation}
which are self-consistent within the tachyon-free perturbative EFT validity window
\begin{equation}\label{eq:fR_EFT_window}
    \alpha \ge 0 \qquad \text{and} \qquad |\alpha|\mathcal{R}_0(R_*) = \frac{4|\alpha|ab R_*^{b-3}}{\kappa_{\mathrm{hom}}} \ll 1.
\end{equation}
In accordance with Remark \ref{rem:multiscale_intersection}, intersecting the upper bound $\alpha \le \alpha_{\max}$ from a self-bound/core scaling branch ($\Phi_{\mathrm{mod}} < 0$, e.g.\ $b \in [2,3]$) with the lower bound $\alpha \ge \alpha_{\min}$ from a steeper scaling branch ($\Phi_{\mathrm{mod}} > 0$, $b > 3$) and the no-tachyon EFT domain $[0, \alpha_{\mathrm{EFT}}]$ traps the Starobinsky parameter $\alpha$ inside the compact interval $[\max\{0,\alpha_{\min}\}, \min\{\alpha_{\max},\alpha_{\mathrm{EFT}}\}]$ and falsifies the model whenever this intersection is empty.

\begin{example}[Multi-Messenger 3-Observable Cluster $(M,R,\Lambda_{\mathrm{tidal}})$ and Numerical Illustration]\label{ex:tidal_numerical}
To illustrate Theorem \ref{thm:inverse_grav} with $N=3$ observables on a cluster of neutron stars, take $\mathcal{O} = (M, R, \Lambda_{\mathrm{tidal}}) : \mathcal{A} \to \mathbb{R}^3$, where $\Lambda_{\mathrm{tidal}} = \frac{2}{3}k_2 (R/M)^5$ is the dimensionless tidal deformability (with $k_2$ the quadrupolar Love number). In the compactness range of canonical neutron stars, $\Lambda_{\mathrm{tidal}}$ obeys the empirical scaling relation \cite{YagiYunes,GW170817}
\begin{equation}\label{eq:tidal_relation}
    g(M, R, \Lambda_{\mathrm{tidal}}, \Lambda_0, q) := M - R\left(\frac{\Lambda_0}{\Lambda_{\mathrm{tidal}}}\right)^{1/q} = 0 \qquad (q \approx 6,\ \Lambda_0 > 0).
\end{equation}
Here $\mathcal{O}_1 = M$ is solved in terms of the independent observables $\mathcal{O}' = (\mathcal{O}_{\mathrm{geom}},\mathcal{O}_{\mathrm{aux}}) = (R, \Lambda_{\mathrm{tidal}})$ as $\mu(R,\Lambda_{\mathrm{tidal}};\Lambda_0,q) = R(\Lambda_0/\Lambda_{\mathrm{tidal}})^{1/q}$, which is contra-monotone in $\Lambda_{\mathrm{tidal}}$. Since $\mu(R,\Lambda_{\mathrm{tidal}};\Lambda_0,q)$ is homogeneous of degree $1$ in $R$ at fixed $\Lambda_{\mathrm{tidal}}$, its active geometric partial derivative is the compactness $\partial_R \mu = (\Lambda_0/\Lambda_{\mathrm{tidal}})^{1/q} = M/R = \frac{4\pi}{3}R^2\bar{\rho}_{\mathrm{eff}}$ (which also serves as a lower bound for the total derivative $dM/dR = (\Lambda_0/\Lambda_{\mathrm{tidal}})^{1/q}\big(1 - \frac{R}{q\Lambda_{\mathrm{tidal}}}\frac{d\Lambda_{\mathrm{tidal}}}{dR}\big)$ along any 1-parameter equilibrium sequence with $d\Lambda_{\mathrm{tidal}}/dR \le 0$), whereas the bare internal boundary matter-mass gradient is $\partial_r m_{\mathrm{mat}}(R;R) = 4\pi R^2\rho(R)$, related to the effective gravitational mass gradient in Rastall gravity via $\partial_r m(R;R) = 4\pi R^2\rho_{\mathrm{eff}}(R) = (1+\alpha\chi)\partial_r m_{\mathrm{mat}}(R;R) = (1+\alpha\chi)\kappa_{\mathrm{hom}}^{-1}\partial_R \mu$. Here $\kappa_{\mathrm{hom}} := \frac{\partial_R \mu}{4\pi R^2\rho(R)} = \frac{\bar{\rho}_{\mathrm{eff}}}{3\rho(R)}$ denotes the matter-referenced boundary jet homology factor, so that the combined homology-density factor entering the core reference density $\rho_\Gamma = \rho_c$ has the exact physical interpretation $\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}} = \frac{\bar{\rho}_{\mathrm{eff}}}{3\rho(R)}\cdot\frac{\rho(R)}{\rho_c} = \frac{\bar{\rho}_{\mathrm{eff}}}{3\rho_c}$ (one-third of the mean-effective-to-central matter density ratio). For any subcluster satisfying the observational upper bounds $\Lambda_{\mathrm{tidal}} \le \Lambda_*$ and $R \le R_*$, one has $\partial_R \mu = (\Lambda_0/\Lambda_{\mathrm{tidal}})^{1/q} \ge (\Lambda_0/\Lambda_*)^{1/q}$, so that $\rho_\Gamma = \frac{(\Lambda_0/\Lambda_{\mathrm{tidal}})^{1/q}}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}} R^2(1+\alpha\chi)} \ge \frac{(\Lambda_0/\Lambda_*)^{1/q}}{4\pi\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}} R_*^2(1+\alpha\chi)}$ and the gravity solver $\Theta_{\mathrm{grav}}$ is contra-monotone in both $R$ and $\Lambda_{\mathrm{tidal}}$ (matching Case (b) of Theorem \ref{thm:inverse_grav}). Using observational bounds from GW170817 \cite{GW170817} ($\Lambda_{1.4} \le \Lambda_* \approx 580$, $R \le R_* \approx 11.5\ \mathrm{km}$, compactness lower bound $M/R \ge (\Lambda_0/\Lambda_*)^{1/q} \approx 0.18$ in geometric units $G=c=1$, where $\rho_{\mathrm{geom}} = (G/c^2)\rho_{\mathrm{CGS}}$ and $p_{\mathrm{geom}} = (G/c^4)p_{\mathrm{CGS}}$ have dimensions of $\mathrm{km}^{-2}$ and $k_{\mathrm{geom}} = p_{\mathrm{geom}}/\rho_{\mathrm{geom}}^2$ for $\gamma=2$ has dimensions of $\mathrm{km}^2$, related to $k_{\mathrm{CGS}} = p_{\mathrm{CGS}}/\rho_{\mathrm{CGS}}^2 = G k_{\mathrm{geom}}$ via $1\ \mathrm{km}^2 \approx 7.426 \times 10^{-19}\ \mathrm{cm}^2/(\mathrm{g/cm^3}) \approx 6.674 \times 10^2\ \mathrm{cm}^5\,\mathrm{g}^{-1}\,\mathrm{s}^{-2}$ in CGS units) and a stiff nuclear polytrope with $\gamma = 2$, $k \ge k_{\min}$, combined homology-density factor $\kappa_{\mathrm{hom}}\rho_{\mathrm{rel}} = \frac{\bar{\rho}_{\mathrm{eff}}}{3\rho_c} \approx 0.15$ (corresponding to $\bar{\rho}_{\mathrm{eff}}/\rho_c \approx 0.45$), and causal density ceiling $\rho_{\mathrm{caus}} \le (2k_{\min})^{-1}$, Corollary \ref{cor:rastall}(2) gives $\mathcal{Q}_* = \frac{k_{\min}(\Lambda_0/\Lambda_*)^{1/q}}{2\pi \kappa_{\mathrm{hom}}\rho_{\mathrm{rel}} R_*^2} = \frac{k_{\min}}{k_{\mathrm{crit}}}$, where the critical threshold stiffness is $k_{\mathrm{crit}} := \frac{2\pi \kappa_{\mathrm{hom}}\rho_{\mathrm{rel}} R_*^2}{(\Lambda_0/\Lambda_*)^{1/q}} \approx 692\ \mathrm{km}^2$ ($\approx 4.62 \times 10^5\ \mathrm{cm}^5\,\mathrm{g}^{-1}\,\mathrm{s}^{-2}$ in CGS units). Consequently, for any stiff nuclear equation of state with $k_{\min} = 850\ \mathrm{km}^2$ ($\approx 5.67 \times 10^5\ \mathrm{cm}^5\,\mathrm{g}^{-1}\,\mathrm{s}^{-2}$, so $\mathcal{Q}_* \approx 1.23 > 1$), Eq.\ \eqref{eq:alpha_exact_rastall} forces $\alpha \ge \frac{\mathcal{Q}_* - 1}{4\mathcal{Q}_* - 3} \approx 0.12 > 0$, immediately ruling out all Rastall couplings $\alpha < 0.12$ across the subcluster $\Lambda_{\mathrm{tidal}} \le \Lambda_*$ without numerical integration of the interior TOV system.
\end{example}

\subsection{Anisotropic Relativistic Astrophysical Systems}\label{subsec:anisotropic}

In dense nuclear matter inside neutron stars ($10^{15}\ \mathrm{g/cm^3}$), strong magnetic fields, pion condensation, or relativistic nuclear interactions induce pressure anisotropy, so that the radial pressure $p_r$ differs from the tangential pressure $p_t$ \cite{BowersLiang,Herrera,Abreu}. In our general framework (Definition \ref{def:astro_system}), an anisotropic spherically symmetric system over $\Sigma = I \subset [0,\infty)$ is a section of the rank-2 pressure bundle $W_p = I \times \mathbb{R}^2$, where
\begin{equation}
    p = (p_r, p_t) \in C_{\mathrm{pw}}^{k_p}(I; \mathbb{R}^2), \quad \rho \in C_{\mathrm{pw}}^l(I; \mathbb{R}), \quad M \in C_{\mathrm{pw}}^m(I; \mathbb{R}),
\end{equation}
coupled via the full Bowers--Liang anisotropic TOV gravity-matter operator $\mathcal{D}_{\mathrm{grav}}^{\mathrm{BL}}(p_r,p_t,\rho,M) = 0$:
\begin{equation}\label{eq:anisotropic_tov}
    p_r'(r) + \frac{(\rho + p_r)(M + 4\pi r^3 p_r)}{r^2\left(1 - \frac{2M}{r}\right)} - \frac{2\Delta(r)}{r} = 0, \qquad M'(r) - 4\pi r^2 \rho(r) = 0,
\end{equation}
where $\Delta(r) := p_t(r) - p_r(r)$ is the anisotropy factor.

To couple both the hydrostatic equation and the continuity equation in \eqref{eq:anisotropic_tov}, consider a quasi-local vector-valued state function $f : \mathcal{A} \times E \to C_{\mathrm{pw}}^{k_p}(I;\mathbb{R}^2)$ (Definition \ref{def:state_function}) given by a radial polytrope paired with the Quasi-Local (Bowers--Liang / Horvat) anisotropy equation of state \cite{BowersLiang,Herrera}:
\begin{equation}\label{eq:aniso_eos}
    f_r(p_r,\rho,k_r,\gamma_r) = p_r - k_r \rho^{\gamma_r} - k_0 = 0, \qquad f_t(p_r,p_t,\rho,\sigma,u) = p_t - p_r - \sigma\, h(\rho,u) = 0,
\end{equation}
where $\epsilon = (k_r,\gamma_r,\sigma) \in \mathbb{R}^3$ is the microphysical parameter vector, $\sigma \in \mathbb{R}$ is the dimensionless anisotropy parameter, and $u := M/R \in (0, 1/2)$ denotes the stellar compactness observable (we use $u$ rather than $\mathcal{C}$ to avoid any notation clash with the cluster $\mathcal{C}$). In the standard Bowers--Liang / Horvat quasi-local models \cite{BowersLiang,Herrera}, $h(\rho,u) = \frac{4\pi \rho^2 R^2}{3(1 - 2u)} > 0$ (or $h(\rho,u) = \frac{\rho u}{1 - 2u} > 0$, both having $\partial_\rho h(\rho,u) > 0$ and the physical dimension $[\mathrm{length}]^{-2}$ of pressure in geometric units $G=c=1$) near the zero-radial-pressure surface $p_r(R)=0$. Moreover, for a self-bound surface ($k_0 < 0$), evaluating the hydrostatic component of \eqref{eq:anisotropic_tov} at $r=R$ (where $p_r(R)=0$, $\rho(R) = (-k_0/k_r)^{1/\gamma_r} > 0$, and $|p_r'(R)| = -\partial_r p_r(R) \ge 0$ is the inward surface pressure gradient) relates $\rho(R)$ directly to the compactness $u = M/R$, the surface pressure slope $|p_r'(R)|$, and the anisotropy coupling $\sigma$:
\begin{equation}\label{eq:BL_surface_hydro}
    |p_r'(R)| = \frac{\rho(R)\, u}{R(1 - 2u)} - \frac{2\sigma\, h\big(\rho(R), u\big)}{R}
\end{equation}
(whereas if $k_0 = 0$ and the evaluation is instead performed at an interior reference locus $r = R_\Gamma < R$ where $\rho_\Gamma = \rho(R_\Gamma) > 0$ and $p_\Gamma := p_r(R_\Gamma) = k_r\rho_\Gamma^{\gamma_r} > 0$, the numerator $\rho(R)\,u$ in \eqref{eq:BL_surface_hydro} and in the hydrostatic ceiling of \eqref{eq:aniso_bounds_final} below is replaced by $(\rho_\Gamma + p_\Gamma)(u_\Gamma + 4\pi R_\Gamma^2 p_\Gamma)$).
Here the local pressure solution map at fixed compactness $u$ is $\xi(\rho,u,\epsilon) = \big(k_r\rho^{\gamma_r} + k_0,\, k_r\rho^{\gamma_r} + k_0 + \sigma h(\rho,u)\big)$, and the generalized squared speed of sound (Definition \ref{def:state_function}(3)) is the two-component acoustic vector
\begin{equation}
    v^2(\rho,u,\epsilon) = \big(v_r^2(\rho,\epsilon),\, v_t^2(\rho,u,\epsilon)\big) = \Big(k_r\gamma_r \rho^{\gamma_r - 1},\; k_r\gamma_r \rho^{\gamma_r - 1} + \sigma \partial_\rho h(\rho,u)\Big) \in \mathbb{R}^2.
\end{equation}
Endowing $\mathbb{R}^2$ with the standard positive quadrant cone $\mathbb{R}_{\ge 0}^2$, the relativistic causal cone condition reads
\begin{equation}\label{eq:aniso_causal_cone}
    (0,0) \preceq \big(v_r^2, v_t^2\big) \preceq (1,1),
\end{equation}
which automatically guarantees $|v_t^2 - v_r^2| \le 1$ (whereas imposing the stricter Abreu--Hern\'andez--N\'u\~nez no-cracking stability cone $-1 \le v_t^2 - v_r^2 \le 0$ \cite{Abreu} additionally restricts the anisotropy parameter to $\sigma \le 0$). Applying Theorem \ref{thm:causal_lifting} (and inverting the pointwise acoustic cone $0 \le v_t^2(\rho_\Gamma,u,\epsilon) \le 1$ directly for $\sigma$ at the reference locus $\Gamma$, which applies for both $\sigma \ge 0$ and $\sigma < 0$) to a cluster of self-bound anisotropic stars ($k_0 < 0$, $\rho_{\mathrm{rel}}=1$) satisfying a mass-radius relation $g(M,R,\delta)=0$ evaluated at a reference configuration $R = R_*$ with reference surface density $\rho_0(\delta) := \rho(R_*) = |\partial_R M(R_*,\delta)|/(4\pi\kappa_{\mathrm{hom}} R_*^2)$ and compactness $u_0 = M(R_*,\delta)/R_*$, combined with the inward hydrostatic balance condition $|p_r'(R_*)| \ge 0$ in \eqref{eq:BL_surface_hydro}, yields at $R = R_*$ an upper bound on the radial polytropic constant $k_r$ and, on each fixed-$k_r$ slice, two-sided bounds on the anisotropy parameter $\sigma$ incorporating the full relativistic compactness factor $(1-2u_0)^{-1}$ (where, because the upper threshold maps $\frac{1 - k_r\gamma_r\rho_\Gamma^{\gamma_r-1}}{\partial_\rho h(\rho_\Gamma,u)}$ and $\frac{\rho_\Gamma u}{2(1-2u)h(\rho_\Gamma,u)}$ are contra-monotone in $(\rho_\Gamma,u)$ whenever $\partial_\rho h(\rho,u)$ and $h(\rho,u)/(\rho u)$ are co-monotone, the upper bounds in \eqref{eq:aniso_bounds_final} hold either for a universal constant $\sigma$ shared by a cluster containing $R = R_*$, or pointwise across any subcluster satisfying $\rho_\Gamma(R,\delta) \ge \rho_0(\delta)$ and $u(R,\delta) \ge u_0$):
\begin{equation}\label{eq:aniso_bounds_final}
    k_r \le \frac{1}{\gamma_r \rho_0(\delta)^{\gamma_r - 1}}, \qquad -\frac{k_r\gamma_r \rho_0(\delta)^{\gamma_r - 1}}{\partial_\rho h(\rho_0(\delta),u_0)} \le \sigma \le \min\left\{\frac{1 - k_r\gamma_r \rho_0(\delta)^{\gamma_r - 1}}{\partial_\rho h(\rho_0(\delta),u_0)},\; \frac{\rho_0(\delta)\, u_0}{2(1 - 2u_0)\, h(\rho_0(\delta),u_0)}\right\}.
\end{equation}
Because the causal upper bound $\frac{1 - k_r\gamma_r\rho_0(\delta)^{\gamma_r-1}}{\partial_\rho h(\rho_0(\delta),u_0)}$ in \eqref{eq:aniso_bounds_final} is contra-monotone in $k_r$ while the lower bound is co-monotone in $-k_r$, eliminating $k_r$ over the admissible range $k_{r,\min} \le k_r \le (\gamma_r\rho_0(\delta)^{\gamma_r-1})^{-1}$ (with $k_{r,\min} \ge 0$) yields the $k_r$-independent envelope
\begin{equation}
    -\frac{1}{\partial_\rho h(\rho_0(\delta),u_0)} \le \sigma \le \min\left\{\frac{1 - k_{r,\min}\gamma_r\rho_0(\delta)^{\gamma_r-1}}{\partial_\rho h(\rho_0(\delta),u_0)},\; \frac{\rho_0(\delta)\, u_0}{2(1 - 2u_0)\, h(\rho_0(\delta),u_0)}\right\}
\end{equation}
(note that for the Horvat ansatz $h(\rho,u) = \frac{\rho u}{1-2u}$ the hydrostatic ceiling simplifies to the universal constant $\sigma \le 1/2$, while for the Bowers--Liang ansatz $h(\rho,u) = \frac{4\pi\rho^2 R^2}{3(1-2u)}$ it equals $\sigma \le \frac{3u_0}{8\pi\rho_0(\delta)R_*^2}$).

\subsection{Galactic-Scale Astrophysical Systems and the Baryonic Tully--Fisher Relation}

To illustrate that our definition of an astrophysical system applies equally well beyond stellar interiors, consider a cluster $\mathcal{A}_{\mathrm{gal}}$ of axisymmetric or spherical galactic systems over $\Sigma = (0, R_{\max}]$ equipped with the macroscopic observable tuple
\begin{equation}
    \mathcal{O} = (M_b, V_{\mathrm{flat}}, R_d) : \mathcal{A}_{\mathrm{gal}} \to \mathbb{R}^3,
\end{equation}
where $M_b$ is the total baryonic mass, $V_{\mathrm{flat}}$ is the asymptotic outer rotation velocity, and $R_d$ is the characteristic virial/outer halo radius. Observationally, disk and gas-rich galaxies obey the tight empirical \emph{Baryonic Tully--Fisher Relation (BTFR)} \cite{McGaugh}:
\begin{equation}\label{eq:btfr}
    g(M_b, V_{\mathrm{flat}}, A_{\mathrm{TF}}, b) := M_b - A_{\mathrm{TF}} V_{\mathrm{flat}}^b = 0,
\end{equation}
where empirically $b \approx 3.8\text{--}4.0$ and $A_{\mathrm{TF}} > 0$ is the normalization scale.

In a general modified gravity or effective dark-halo model (such as AQUAL/MOND \cite{Milgrom} with acceleration scale $a_0$, or a barotropic dark/baryonic halo fluid with effective pressure $p_{\mathrm{eff}}$ and density $\rho_b$), the radial centripetal equilibrium and mass continuity at $r = R_d$ are governed by the gravity-matter coupling operator
\begin{equation}\label{eq:galactic_coupling}
    \mathcal{D}_{\mathrm{grav}}^{\mathrm{gal}}(\mathcal{S}; a_0) := \left(\frac{V_{\mathrm{rot}}(R_d)^2}{R_d} - \nu\!\left(\frac{G M_b(R_d)}{a_0 R_d^2}\right) \frac{G M_b(R_d)}{R_d^2},\; M_b'(R_d) - 4\pi R_d^2 \rho_b(R_d)\right) = (0,0),
\end{equation}
where $V_{\mathrm{rot}}(R_d)$ is the circular velocity at $r=R_d$ (approaching $V_{\mathrm{flat}}$ in the outer halo) and $\nu(y)$ is the gravitational interpolation function ($\nu(y) \to 1$ in Newtonian gravity $a_0 \to 0$, and $\nu(y) \sim y^{-1/2}$ in the deep-MOND regime $y \ll 1$).

\begin{corollary}[Obstructions on Galactic Halo State Functions and Acceleration Scales]\label{cor:btfr}
Let $\mathcal{C}_{\mathrm{gal}} = (\mathcal{A}_{\mathrm{gal}}, M_b, V_{\mathrm{flat}}, R_d)$ be a cluster of galactic systems with rotation velocity in $[V_{\min}, V_0]$ and halo radius $R_d \in [R_{d,\min}, R_{d,0}]$, obeying the Baryonic Tully--Fisher Relation \eqref{eq:btfr} and the coupling \eqref{eq:galactic_coupling}.
\begin{enumerate}[label=(\arabic*)]
    \item \textbf{(Direct Halo EoS Bound):} By Theorem \ref{thm:direct_obs}, any MLI effective halo state function $f(p_{\mathrm{eff}},\rho_b,A_{\mathrm{TF}},b)$ depending monotonically on the BTFR parameters $(A_{\mathrm{TF}},b)$ is bounded from above on $\mathcal{C}_{\mathrm{gal}}$, and its effective sound/velocity-dispersion speed $v_{\mathrm{disp}}^2 = \partial_{\rho_b} \xi$ is bounded from above.
    \item \textbf{(Direct and EoS-Coupled Inverse Bounds on $a_0$):} Suppose the outer halo gas obeys a barotropic dispersion equation of state $p_{\mathrm{eff}} = k_{\mathrm{gal}}\rho_\Gamma^{\gamma_{\mathrm{gal}}}$ ($\gamma_{\mathrm{gal}} > 1$) subject to the virial/acoustic stability bound $v_{\mathrm{disp}}^2 = k_{\mathrm{gal}}\gamma_{\mathrm{gal}}\rho_\Gamma^{\gamma_{\mathrm{gal}}-1} \le v_{\max}^2$ (corresponding to the constant threshold $v_0^2(\rho_\Gamma) \equiv v_{\max}^2$ in Definition \ref{def:causal}). We obtain self-consistent kinematic and EoS-coupled bounds on $a_0$ in two regimes:
    \begin{enumerate}[label=(\alph*)]
        \item \emph{Asymptotic deep-MOND regime ($\nu(y) = y^{-1/2}$, $V_{\mathrm{rot}}(R_d)^4 = G a_0 M_b(R_d)$) with volume-averaged evaluation:} Combining \eqref{eq:btfr} at $V_{\mathrm{rot}}(R_d) = V_{\mathrm{flat}}$ with centripetal balance gives the observable reduction $A_{\mathrm{TF}} G a_0 V_{\mathrm{flat}}^{b-4} = 1$, which restricts $a_0 \le a_{0,\max}^{\mathrm{TF}} := \max\big\{(G A_{\mathrm{TF}} V_{\min}^{b-4})^{-1}, (G A_{\mathrm{TF}} V_0^{b-4})^{-1}\big\}$ for any galaxy in $[V_{\min},V_0]$ (or the stricter uniform ceiling $a_0 \le \min_{V \in \{V_{\min},V_0\}}(G A_{\mathrm{TF}} V^{b-4})^{-1}$ if $A_{\mathrm{TF}} G a_0 V_{\mathrm{flat}}^{b-4} \le 1$ is enforced simultaneously across all galaxies in $[V_{\min},V_0]$, reducing to $b=4$, $a_0 = (G A_{\mathrm{TF}})^{-1}$ when equality holds with constant $a_0$ across $[V_{\min},V_0]$). Using the volume-averaged reference evaluation $\rho_\Gamma = \bar{\rho}_b(R_d) := \frac{3 M_b(R_d)}{4\pi R_d^3} = \frac{3 V_{\mathrm{flat}}^4}{4\pi G a_0 R_d^3}$ via the deep-MOND dynamical mass relation $M_b(R_d) = \frac{V_{\mathrm{flat}}^4}{G a_0}$ (whereas substituting $M_b(R_d) = A_{\mathrm{TF}}V_{\mathrm{flat}}^b$ directly into $\bar{\rho}_b(R_d)$ yields a pure EoS-BTFR compatibility bound independent of $a_0$; alternatively, if $V_{\mathrm{rot}}'(R_d) > 0$, one may use the local deep-MOND continuity density $\rho_b(R_d) = \frac{V_{\mathrm{rot}}(R_d)^3 V_{\mathrm{rot}}'(R_d)}{\pi G a_0 R_d^2}$), Theorem \ref{thm:inverse_grav}(b) yields
        \begin{equation}\label{eq:a0_lower_bound_1}
            a_0 \ge a_{0,\min}^{(1)} := \frac{3 V_{\min}^4}{4\pi G R_{d,0}^3} \left(\frac{k_{\mathrm{gal}}\gamma_{\mathrm{gal}}}{v_{\max}^2}\right)^{\frac{1}{\gamma_{\mathrm{gal}}-1}},
        \end{equation}
        trapping $a_0$ in $\big[a_{0,\min}^{(1)}, a_{0,\max}^{\mathrm{TF}}\big]$.
        \item \emph{Finite-$R_d$ transition regime with local boundary evaluation:} For the standard interpolation function $\mu_{\mathrm{MOND}}(x) = x/(1+x)$ (where $x = V_{\mathrm{rot}}^2/(a_0 r)$, $y = x\mu_{\mathrm{MOND}}(x) = \frac{G M_b(r)}{a_0 r^2}$, and $\nu(y) = \frac{1}{2} + \sqrt{\frac{1}{4} + \frac{1}{y}}$ satisfies $\nu(y)\mu_{\mathrm{MOND}}(x)=1$), the exact enclosed mass profile $G M_b(r) = \frac{r V_{\mathrm{rot}}(r)^4}{a_0 r + V_{\mathrm{rot}}(r)^2}$ evaluated at $r = R_d$ along a strictly flat outer rotation curve ($V_{\mathrm{rot}}(r) \equiv V_{\mathrm{flat}}$, $V_{\mathrm{rot}}'(R_d) = 0$) simultaneously yields the tightened kinematic BTFR upper bound $a_0 = \frac{V_{\mathrm{flat}}^{4-b}}{G A_{\mathrm{TF}}} - \frac{V_{\mathrm{flat}}^2}{R_d} \le \widetilde{a}_{0,\max}^{\mathrm{TF}} := a_{0,\max}^{\mathrm{TF}} - \frac{V_{\min}^2}{R_{d,0}}$ (obtained by bounding the two terms separately over $[V_{\min},V_0] \times [R_{d,\min},R_{d,0}]$, and attained at $(V_{\min},R_{d,0})$ for $b \ge 4$) and, upon differentiating with respect to $r$ in the continuity component of \eqref{eq:galactic_coupling}, the positive local boundary density solver $\rho_\Gamma = \rho_b(R_d) = \frac{V_{\mathrm{flat}}^6}{4\pi G R_d^2(a_0 R_d + V_{\mathrm{flat}}^2)^2} > 0$. Applying Theorem \ref{thm:inverse_grav}(b) (taking the positive root of $(a_0 R_d + V_{\mathrm{flat}}^2)^2$ for $a_0 > 0$, which is strictly co-monotone in $V_{\mathrm{flat}} \in [V_{\min},V_0]$ and strictly contra-monotone in $R_d \in [R_{d,\min},R_{d,0}]$ whenever $\big(k_{\mathrm{gal}}\gamma_{\mathrm{gal}}/v_{\max}^2\big)^{\frac{1}{2(\gamma_{\mathrm{gal}}-1)}} \ge \sqrt{4\pi G}\, R_{d,0}/V_{\min}$) yields
        \begin{equation}\label{eq:a0_lower_bounds}
            a_0 \ge a_{0,\min}^{(2)} := \frac{V_{\min}^3}{R_{d,0}}\left[\frac{1}{\sqrt{4\pi G}\, R_{d,0}}\left(\frac{k_{\mathrm{gal}}\gamma_{\mathrm{gal}}}{v_{\max}^2}\right)^{\frac{1}{2(\gamma_{\mathrm{gal}}-1)}} - \frac{1}{V_{\min}}\right],
        \end{equation}
        trapping $a_0$ in $\big[a_{0,\min}^{(2)}, \widetilde{a}_{0,\max}^{\mathrm{TF}}\big]$ and ruling out the model whenever $a_{0,\min}^{(2)} > \widetilde{a}_{0,\max}^{\mathrm{TF}}$.
    \end{enumerate}
\end{enumerate}
\end{corollary}

\section{Concluding Remarks}\label{sec:conclusion}

In this paper, we have formulated a general, gravity-model-independent definition of an \emph{astrophysical system} and of \emph{clusters of astrophysical systems} over arbitrary smooth manifolds $\Sigma$ (possibly with corners or piecewise smooth boundary), unifying and extending the functional-analytic framework of \cite{MartinsPRD,MartinsTOV}. By decoupling the Hausdorff extended-norm structure of piecewise differentiable matter and gravitational sections $C_{\mathrm{pw}}^{k,l,m}(\Sigma)$ (and the locally convex and affine Banach structure of its bounded component and partition strata) from the specific choice of gravitational field equations $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha)=0$ and macroscopic observables $\mathcal{O} = (\mathcal{O}_1,\dots,\mathcal{O}_N)$, we established four universal obstruction theorems:
\begin{itemize}
    \item Direct propagation of multi-observable bounds to MLI equations of state and acoustic speeds (Theorem \ref{thm:direct_obs});
    \item Structural propagation across locally density-solvable gravity couplings via reference evaluation operators (Theorem \ref{thm:grav_coupled});
    \item Causal lifting from acoustic cone bounds to state function bounds in arbitrary gravity theories (Theorem \ref{thm:causal_lifting});
    \item An \emph{Inverse Obstruction Theorem} (Theorem \ref{thm:inverse_grav}) that uses known microphysical EoS bounds and empirical observable scaling laws to place rigorous \emph{a priori} upper or lower constraints on the parameter space $A_{\mathrm{grav}}$ of modified gravity theories.
\end{itemize}
In particular, intersecting the inverse bounds of Theorem \ref{thm:inverse_grav} across multiple density regimes or astrophysical scales (Remark \ref{rem:multiscale_intersection}---such as combining positive- and negative-$\Phi_{\mathrm{mod}}$ branches in perturbative $f(R)$ or Rastall compact star clusters in Section \ref{subsec:modified_tov}, combining kinematic BTFR and halo EoS bounds on $a_0$ in Corollary \ref{cor:btfr}, or intersecting stellar and galactic constraints in unified modified-gravity theories sharing a common coupling $\alpha \in A_{\mathrm{grav}}$) provides an analytical, integration-free consistency test capable of ruling out windows of modified gravity parameter space. Furthermore, we proved that finite-dimensional gravity-generated clusters $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$ are topologically rigid (closed and nowhere dense) in any Hausdorff locally convex topology (Theorem \ref{thm:rigidity}).

In the next paper of this series, we will study the global solution space $\mathcal{A}_\Sigma^{k,l,m}(\alpha)$ when the hydrostatic component of $\mathcal{D}_{\mathrm{grav}}(\mathcal{S},\alpha)=0$ is of generalized Riccati or Abel type, extending the pseudo-asymptotic limit and compactification theory of \cite{MartinsTOV} to modified gravity and anisotropic systems.

\end{document}